\documentclass[a4paper,UKenglish,cleveref,autoref,thm-restate]{lipics-v2021}
\hideLIPIcs
\makeatletter
\let\l@UKenglish\l@english
\makeatother
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta}
\usepackage{float}
\newfloat{algorithm}{t}{loa}
\floatname{algorithm}{Algorithm}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\CC}{\mathcal C}
\newcommand{\MM}{\mathcal M}
\newcommand{\RR}{\mathcal A_R}
\newcommand{\UP}{\mathrm{UP}}
\newcommand{\QAr}{\mathcal N_{\omega}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Hit}{\operatorname{Hit}}
\newcommand{\Hits}{\operatorname{Hits}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Val}{\operatorname{Val}}
\newcommand{\Read}{\operatorname{Read}}
\newcommand{\Pow}{\operatorname{Pow}}
\newcommand{\Code}{\operatorname{Code}}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\Prov}{\operatorname{Prov}}
\newcommand{\QL}{Q_L}
\newcommand{\TL}{T_L}
\newcommand{\DL}{D_L}
\newcommand{\aux}{\bar\gamma}
\newcommand{\auxint}{\bar\gamma^{\circ}}
\newcommand{\cnt}[2][\aux]{\kappa_{#1}(#2)}
\newcommand{\ev}[1]{#1^{\infty}}
\newcommand{\evr}[2]{#1^{\infty}_{#2}}
\newcommand{\restr}[2]{#1|_{#2}}
\newcommand{\ppart}[2]{#1_{(#2)}}
\newcommand{\every}{\textup{[}\ensuremath{\forall\aux}\textup{]}}
\newcommand{\intended}{\textup{[}\ensuremath{\auxint}\textup{]}}
\newif\ifrestating
\newcommand{\proofin}[1]{\ifrestating\else\space\textup{(#1)}\fi}
\newcommand{\useref}[2]{#1~\ref{#2} (p.~\pageref{#2})}

\title{Which Presburger Relations Can~Be~Added~to~Multiplication?}
\titlerunning{Presburger Relations and Multiplication}
\author{Szilárd Zsolt Fazekas}{Akita University, Japan}{szilard.fazekas@ie.akita-u.ac.jp}{https://orcid.org/0000-0001-5319-0395}{}
\author{Florin Manea}{University of Göttingen, Germany}{florin.manea@cs.uni-goettingen.de}{https://orcid.org/0000-0001-6094-3324}{}
\author{Stefan Siemer}{University of Göttingen, Germany}{stefan.siemer@cs.uni-goettingen.de}{https://orcid.org/0000-0001-7509-8135}{}
\author{Timo Specht}{University of Göttingen, Germany}{timo.specht@stud.uni-goettingen.de}{https://orcid.org/0009-0001-0175-8345}{}
\authorrunning{S. Z. Fazekas, F. Manea, S. Siemer, and T. Specht}
\Copyright{Szilárd Zsolt Fazekas, Florin Manea, Stefan Siemer, and Timo Specht}
\funding{This work was supported by JSPS KAKENHI Grant Numbers JP23K10976 and JP26K14700.}

\begin{document}
\maketitle

\begin{abstract}
We classify the relations definable from addition that preserve decidability when added to multiplication on the positive integers. They are exactly the Boolean combinations of unary ultimately periodic tests and of equations $ax_i=bx_j$ with fixed positive integers $a,b$, and all of them can be added at once. Every other Presburger relation gives a theory many-one equivalent to true arithmetic.

The dividing line is drawn prime by prime. Fixing the exponent of a prime $p$ in each argument leaves a relation on the remaining factors, and $p$ is a \emph{splitting prime} if only finitely many such relations arise. Decidability is equivalent to splitting at infinitely many primes, to tree-automaticity and to having infinitely many automorphisms. Otherwise the splitting primes are finitely many and computable. Their product is the least $m$ for which arithmetic on the progression $1,1+m,1+2m,\ldots$ is definable, ordinary addition is definable exactly when there are none, and allowing parameters changes neither answer. Conversely, we decide which relations definable from multiplication and ultimately periodic sets are Presburger. As applications, we confirm a conjecture of Korec on the relations definable both from addition and from multiplication, decide regularity of $\{u^k:u\in L,\ k\in H\}$ for regular $L$ and unary regular $H$, and show that every expansion of multiplication that defines a Presburger relation outside the class has an undecidable theory.
\end{abstract}

\section{Introduction}\label{sec:intro}
Presburger arithmetic, the first-order theory of addition on the natural numbers, is decidable \cite{Presburger,Cooper}. So is Skolem arithmetic, the theory of multiplication \cite{Skolem,Most,FV}. Their combination is undecidable. In fact, Julia Robinson \cite{Robinson} defined addition from multiplication and successor alone. While expansions of addition have been studied extensively (Section~\ref{sec:related}), those of multiplication have received less attention \cite{KNO}. Which relations preserve decidability when added to multiplication? Which suffice to define addition? We answer both questions for all relations definable from addition.

The boundary is thin. Consider the two constraints
\[
                       2x=3y \qquad\text{and}\qquad 2x=3y+1
\]
on positive integers. With constants for $2$ and $3$, multiplication alone expresses the first, so adding it preserves decidability. The second differs only by a shift, yet together with multiplication it defines ordinary addition (Corollary~\ref{parallelthm}).

Our input is an arbitrary additive formula, possibly with quantifiers. We add the relation it defines as a \emph{single predicate}. For $y=x+1\lor y=x+3$, for instance, the predicate tests membership in the union. Neither disjunct is supplied separately. Extracting usable information from such unions is the main difficulty in proving undecidability.

Undecidability alone does not give a definition of addition. Join $7n+2$ and $7n+5$ by an undirected edge for each $n\ge0$. With this edge relation and multiplication every positive integer is individually definable, and arithmetic is definable on the progression $1,8,15,\ldots$ of step $7$, with $1+7n$ coding $n$, yet no formula defines successor, even with constants. We determine the least such step for every relation definable from addition. We also confirm a conjecture of Korec (Corollary~\ref{cor:korec}) and answer a question of Cachat on powers of regular languages (Theorem~\ref{thm:powers}).

\subsection{Main results}\label{sec:results}
Write $\N=\{0,1,\ldots\}$ and $D=\{1,2,\ldots\}$. A theory consists of the true first-order sentences of a structure. We work over $D$ to exclude the absorbing element $0$. Proposition~\ref{zero} transfers our criterion and the reductions of Theorem~\ref{failure} to $\N$. Definability is first-order with equality, by default without \emph{parameters} (names for fixed elements). For example, $y=7x$ is definable in $(D,\times)$ with parameter $7$, but the automorphism exchanging the primes $5$ and $7$ precludes a parameter-free definition.

A \emph{Presburger relation} is one definable in $(D,+)$. The unary ones form the family $\UP$ of \emph{ultimately periodic} sets. Each $U\in\UP$ is specified by a threshold $T\ge1$, a period $P\ge1$, the elements of $U$ below $T$ and the residues modulo $P$ that determine membership from $T$ onwards.

\begin{definition}[The class $\CC$]\label{class}
A \emph{$\CC_d$-description} is a finite Boolean combination of \emph{unary tests} $x_i\in U$ with $U\in\UP$ and \emph{ratio tests} $ax_i=bx_j$ with fixed $a,b\in D$, where $1\le i,j\le d$. A relation $R\subseteq D^d$ \emph{belongs to $\CC_d$} if it has such a description. We write $\CC$ when $d$ is clear, and allow both truth values in arity zero.
\end{definition}

Constants are included, since $x_i=c$ means $x_i\in\{c\}$. For example, the conjunction of ``$x_1$ is odd'' and $2x_1=3x_2$ belongs to $\CC_2$, but $2x_1=3x_2+1$ does not. Each of its infinitely many solutions has its own ratio $x_2/x_1$ and its own $x_2$, whereas a relation in $\CC_2$ with finitely many $x_2$ for each $x_1$ has all its points on finitely many lines $bx_2=ax_1$ and $x_2=c$ (Lemma~\ref{cover}).

For a Presburger relation $R$ we compare $\RR=(D,\times,R)$ with $\MM=(D,\times,(U)_{U\in\UP})$. Each formula of $\MM$ uses finitely many sets $U$, given by their finite data. Parameters can increase the expressive power of $\RR$, but $\MM$ already names all singletons.

A \emph{tree-automatic presentation} represents elements by finite labelled trees. Tree automata recognise the codes, equality of represented elements, relations and graphs of operations. The presentation is \emph{injective} if codes are unique. For a finite signature any such presentation gives a decidable theory \cite{BG}. The group $\Aut(\RR)$ consists of the \emph{automorphisms}, the permutations of $D$ preserving multiplication and $R$ in both directions.

Decidability depends on how $R$ treats individual primes. Fix a prime $p$ and write each argument of $R$ uniquely as $x_i=p^{e_i}u_i$, with $p\nmid u_i$, and call $u_i$ its \emph{cofactor}. Fixing the exponents $\bar e\in\N^d$ leaves a relation on the cofactors, the \emph{section}
\[
 R_{p,\bar e}=\{\bar u\in D^d:p\nmid u_i\text{ for all }i,\ R(p^{e_1}u_1,\ldots,p^{e_d}u_d)\}.
\]
If only finitely many distinct sections occur as $\bar e$ varies, $R$ \emph{splits at $p$} and $p$ is a \emph{splitting prime}. The edge relation of the introduction splits at $7$: no endpoint is divisible by $7$, so only the section at $(0,0)$ is nonempty.

\begin{theorem}[Dichotomy]\label{dich}
For every Presburger relation $R$ the following are equivalent.
\begin{enumerate}[(i)]
\item $R\in\CC$.
\item $R$ is definable in $\MM$.
\item The first-order theory of $\RR$ is decidable.
\item $\RR$ has a tree-automatic presentation.
\item $\RR$ has infinitely many automorphisms.
\item $R$ splits at infinitely many primes.
\end{enumerate}
In this case $R$ splits at \emph{every} prime and $\RR$ has a continuum of automorphisms. From a Presburger formula for $R$ we can decide \textup{(i)--(vi)} and, if they hold, compute a $\CC$-description and an injective tree-automatic presentation of $\RR$.
\end{theorem}

Call $m\ge1$ a \emph{step} if $\RR$ defines arithmetic on $1+m\N$ with the coding $[n]_m=1+mn$. This means that the domain $1+m\N$ and the two sets of triples $([i]_m,[j]_m,[i+j]_m)$ and $([i]_m,[j]_m,[ij]_m)$ for $i,j\in\N$ are definable. Each number then has a single representative, compared by ordinary equality, so this defines arithmetic on actual integers rather than interpreting it on a quotient. \emph{True arithmetic} is the theory of $(\N,+,\times)$. Two theories are \emph{many-one equivalent} if each reduces to the other by a computable map on sentences under which a sentence is true exactly when its image is.

\begin{theorem}[Undecidable side]\label{failure}
Given a Presburger formula for $R\notin\CC$, one can compute a step $M$ and parameter-free formulas defining arithmetic on $1+M\N$. Every positive integer coprime to $M$ is definable without parameters. Every automorphism of $\RR$ fixes each prime not dividing $M$, and the theory of $\RR$ is many-one equivalent to true arithmetic.
\end{theorem}

The computed step $M$ depends on choices. Which of its prime factors are unavoidable?

\begin{theorem}[Least step]\label{thm:optimal-step}
For every Presburger relation $R$ and every $m\ge1$ the following are equivalent.
\begin{enumerate}[(i)]
\item Every prime at which $R$ splits divides $m$.
\item Arithmetic on $1+m\N$ with the coding $[n]_m$ is definable in $\RR$ without parameters.
\item The shift $x\mapsto x+m$ on $1+m\N$ has a definable graph in $\RR$ with parameters.
\end{enumerate}
Given a Presburger formula for $R\notin\CC$, we can list its finitely many splitting primes. Their product $\Delta$ ($1$ if there are none) is the least step. The definitions in \textup{(ii)} are effective.

For every Presburger $R$, ordinary addition on $D$ is definable in $\RR$, with or without parameters, if and only if $R$ splits at no prime.
\end{theorem}

Table~\ref{tab:cases} summarises the three cases. Allowing parameters gives no further steps. If $R$ has exactly $s<\infty$ splitting primes, then every automorphism fixes all other primes (Section~\ref{sec:least-step}), so $\lvert\Aut(\RR)\rvert\le s!$, and equality is possible (Proposition~\ref{attained}).

\begin{table}[H]
\small\centering
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
\textbf{Splitting primes} & \textbf{Possible steps} & \textbf{Ordinary addition} & \textbf{Example}\\
\midrule
All primes & None & Undefinable & $2x=3y$\\
Finite, nonempty set & $\Delta,2\Delta,3\Delta,\ldots$ & Undefinable & Undirected edges ($\Delta=7$)\\
None & Every $m\ge1$ & Definable & $2x=3y+1$\\
\bottomrule
\end{tabular*}
\caption{The three cases in Theorems~\ref{dich} and~\ref{thm:optimal-step}. Only the first gives a decidable theory.}\label{tab:cases}
\end{table}

\begin{theorem}[Converse direction]\label{translation}
A relation is definable both in $(D,+)$ and in $\MM$ if and only if it belongs to $\CC$. There is an algorithm that, given a formula of $\MM$, decides whether the relation it defines is a Presburger relation and, if so, outputs a $\CC$-description of it.
\end{theorem}

The first assertion also follows from Theorem~\ref{dich}, so the algorithm is the new part. It is a multiplicative analogue of the tests of Muchnik and Leroux, which decide whether a relation recognised by a finite automaton on base-$k$ expansions is Presburger \cite{Muchnik,Leroux}.

\begin{corollary}[Largest decidable expansion]\label{largest}
Let $\mathcal F$ be a family of Presburger relations with a decidable set of symbols and uniformly computable arities and defining formulas. The theory of $(D,\times,(R)_{R\in\mathcal F})$ is decidable if $\mathcal F\subseteq\CC$, and many-one equivalent to true arithmetic otherwise \textup{(Section~\ref{sec:decidable})}.
\end{corollary}

\subsection{Consequences}\label{sec:consequences}
\begin{restatable}[Transfer]{corollary}{rsTransfer}\label{cor:transfer}
Let $\mathfrak B$ expand $(D,\times)$ by arbitrary relations, and suppose that $\mathfrak B$ defines a Presburger relation $R\notin\CC$ with parameters $\bar c$. Then the theory of $\mathfrak B$ is undecidable, and the automorphisms of $\mathfrak B$ fixing $\bar c$ fix all but finitely many primes. If no parameters are needed, $\mathfrak B$ defines arithmetic on some $1+M\N$, and true arithmetic many-one reduces to its theory\proofin{Appendix~\ref{app:further}}.
\end{restatable}

For example, for every finite parameter set, $(D,\times,\{n^2+1:n\in\N\})$ has an automorphism fixing the parameters and moving infinitely many primes. Thus it defines no Presburger relation outside $\CC$, even with parameters. Yet a decision procedure for its theory would tell whether infinitely many primes have the form $n^2+1$ (Appendix~\ref{app:further}).

The proof of Theorem~\ref{translation} also confirms a conjecture of Korec \cite[p.~119]{KorecList} (Appendix~\ref{app:pure}).

\begin{restatable}[Korec's conjecture]{corollary}{rsKorec}\label{cor:korec}
A relation on $\N$ is definable without parameters both in $(\N,+)$ and in $(\N,\times)$ if and only if it is a Boolean combination of equations $x_i=x_j$, $x_i=0$ and $x_i=1$.
\end{restatable}

The parameter $2$ would already allow $y=2x$ in both structures.

Over one letter, regular languages have ultimately periodic length sets and conversely. Taking powers multiplies lengths by exponents. Since $\MM$ defines $IJ=\{ij:i\in I,\ j\in J\}$ whenever it defines $I,J\subseteq D$, Theorem~\ref{translation} yields the following.

\begin{corollary}[Products of definable sets]\label{cor:cachat}
Given formulas of $\MM$ defining $I,J\subseteq D$, we can decide whether $IJ$ is ultimately periodic and, if so, compute a threshold, a period, the accepted residues and the finite initial segment. This includes ultimately periodic inputs.
\end{corollary}

Cachat \cite[p.~153]{Cachat} asked whether regularity of $\{u^k:u\in L,\ k\in H\}$ is decidable given automata for $L$ over any finite alphabet and $\{a^k:k\in H\}$ over one letter. For unrestricted exponents he solved the one-letter case and the first author solved the general case \cite{FazekasPowers}. \textbf{Theorem~\ref{thm:powers}} answers his question even for $K=H\cap D$ given by a formula of $\MM$. A deterministic automaton tracks which base words produce new powers beyond those supplied by exponent one. If the result is regular, the primitive roots of these witnesses have length at most the number of states. For each such root $p$ we test the entire slice $\{j\ge1:p^j\in L\}K$ by Corollary~\ref{cor:cachat} (Appendix~\ref{app:further}).

\subsection{Overview of the proof}\label{sec:overview}
Sections~\ref{sec:decidable}--\ref{sec:reverse} treat $\CC$. The converse algorithm asks in one sentence of $\MM$ whether tests indexed by the divisors of one integer determine $R$. Sections~\ref{sec:extraction}--\ref{sec:least-step} construct arithmetic from $R\notin\CC$ (Figure~\ref{fig:pipeline}) and find the least step. Theorems~\ref{dich}--\ref{translation} and~\ref{thm:powers} are formalised in Lean~4 (Appendix~\ref{app:lean}).

\begin{figure}[t]
\centering\small
\begin{tikzpicture}[
  box/.style={draw=black!60,rounded corners=2pt,align=flush center,text width=42mm,minimum height=11.5mm,inner sep=1.8pt,fill=black!4},
  arr/.style={-{Stealth[length=2mm]},thick}]
\node[box] (a) {$R\notin\CC$:\\ the cover test rejects\\[1pt]{\scriptsize Section~\ref{sec:membership}}};
\node[box,right=4.7mm of a] (b) {a union of lines, one with positive slope and nonzero intercept\\[1pt]{\scriptsize Section~\ref{sec:extraction}}};
\node[box,right=4.7mm of b] (c) {inputs $t_0\ell$ with $\ell$ prime select any subset of a finite set of large primes\\[1pt]{\scriptsize Section~\ref{sec:support}}};
\node[box,below=5mm of b] (e) {class counts grow by the factor $p$ along the powers of each $p\nmid M$\\[1pt]{\scriptsize Section~\ref{sec:counting}}};
\node[box] (d) at (c|-e) {arithmetic on the numbers of distinct prime factors\\[1pt]{\scriptsize Section~\ref{sec:support}}};
\node[box] (f) at (a|-e) {each integer coprime to $M$ gets its numerical value\\[1pt]{\scriptsize Section~\ref{sec:reading}}};
\draw[arr] (a)--(b); \draw[arr] (b)--(c); \draw[arr] (c)--(d); \draw[arr] (d)--(e); \draw[arr] (e)--(f);
\end{tikzpicture}
\caption{From a failed cover test to arithmetic on $1+M\N$ (Theorem~\ref{failure}). Undecidability is reached in Section~\ref{sec:support}, and testing the primes dividing $M$ then gives the least step $\Delta$ (Section~\ref{sec:least-step}). All formulas quantify over auxiliary integers, whose role Lemma~\ref{lem:guess} and Table~\ref{tab:tiers} explain.}\label{fig:pipeline}
\end{figure}

\subparagraph*{Where can exceptions occur?}
Fix $\bar z$ in $R(\bar z,n)$. The \emph{fibre} $\{n:R(\bar z,n)\}$ is ultimately periodic, with period $P$ independent of $\bar z$ and a threshold that may depend on it. Extend this pattern down to $1$, obtaining $\ev R$. The \emph{exceptions} are the points of $E=R\triangle\ev R$. If $R$ says that $n$ is even or $n=x+1$, then $\ev R$ says that $n$ is even and $E$ says $n=x+1$ with $x$ even. For $R\in\CC$ all exceptions lie on finitely many sets $bn=az_i$ or $n=c$, a \emph{cover}. To find which points occur, we test the restrictions to these sets and the eventual answers recursively (Algorithm~\ref{alg:cover}, Example~\ref{ex:membership}).

\subparagraph*{How can multiplication find the exceptions?}
Multiplication need not let us compare $n$ with the threshold. Instead, fix a positive multiple $e$ of Euler's $\varphi(P)$. For $\gcd(w,P)=1$ we have $nw^e\equiv n\bmod P$, and $nw^e$ tends to infinity with $w$. Thus $\ev R(\bar z,n)$ holds exactly when $R(\bar z,nw^e)$ holds for infinitely many such $w$ (Lemma~\ref{inftest}). We later quantify away \emph{auxiliary integers} such as $P$, keeping $e$ fixed. Reducing the exceptions to two coordinates and bounding fibre sizes gives $L(t,y)$. For large inputs $t$ in each residue class its outputs $y$ follow finitely many lines $y=(A_jt+B_j)/d_j$. One has positive slope and nonzero intercept. In this overview we use $y=t+1\lor y=t+3$.

\begin{table}[t]
\small\centering
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.13\linewidth}>{\raggedright\arraybackslash}p{.36\linewidth}>{\raggedright\arraybackslash}p{.45\linewidth}@{}}
\toprule
 & \textbf{Ambient} $\RR=(D,\times,R)$ & \textbf{Internal} $\QAr\cong(\N,+,\times)$\\
\midrule
element & a positive integer $x$ & $\omega(x)$, its number of distinct prime factors\\
equality & $x=y$ & $\omega(x)=\omega(y)$ (Proposition~\ref{omega})\\
example & $6\ne45$, $5\ne7$ & $\omega(6)=\omega(45)=2$, $\omega(5)=\omega(7)=1$\\
\midrule
values & \multicolumn{2}{>{\raggedright\arraybackslash}p{.81\linewidth}@{}}{$\Read(p,p^k,z)$ implies $\omega(z)=p^k$ (Theorem~\ref{readthm}). $\Val_M(x,X)$ means $\gcd(x,M)=1$ and $X=x$ numerically (Proposition~\ref{valprop}).}\\
\bottomrule
\end{tabular}
\caption{Ambient integers and their internal values.}\label{tab:twocopies}
\end{table}

\subparagraph*{How can we count without addition?}
Call a prime $p$ a \emph{hit} at a prime $\ell$ if $p$ divides some output at $\ell$. For $p>3$ in the example, $\ell\equiv-1\bmod p$ hits and $\ell\equiv1\bmod p$ misses both outputs. By the Chinese remainder theorem and Dirichlet's theorem a single prime $\ell$ can select any subset of a finite set of primes $p>3$. In general we use $t_0\ell$ with $t_0$ fixed to keep the desired lines active. To match two disjoint sets choose one witness prime per pair, selecting just its two members. A product represents a finite set of primes, so we can quantify over the witnesses and check the bijection. Following Woods and Jacobsen \cite{Woods,Jacobsen}, we obtain arithmetic on the numbers $\omega(x)$ of distinct prime factors (Table~\ref{tab:twocopies}). This internal copy $\QAr$ of $(\N,+,\times)$ already gives many-one equivalence with true arithmetic.

\subparagraph*{How does an integer reveal its own value?}
In $\QAr$ both $5$ and $7$ represent $1$. To find the internal number equal to $w$, we compare counts of classes of primes at moduli $v$ and $vw$. For a modulus $v$, say that a prime $\ell$ \emph{accepts} $u$ if $v$ divides some output at $\ell u$, call two primes equivalent if they accept the same numbers $u$, and let $\kappa(v)$ count the infinite classes. For $v=8$ in the example, $\ell$ accepts $u$ exactly when $\ell u\equiv5$ or $7\pmod8$. Primes congruent to $1$ or $3$ accept $u\equiv5,7$, primes congruent to $5$ or $7$ accept $u\equiv1,3$, and $2$ accepts no $u$ and forms a finite class, so $\kappa(8)=2$. For each prime $p$ outside a computable finite set, the counts on successive powers of $p$ eventually grow by the factor $p$. Comparing $\kappa(v)$ and $\kappa(vw)$ for large powers $v$ of $p$ thus reveals the value of $w=p^k$ inside $\QAr$, and unique factorisation gives the value of every integer coprime to the product $M$ of the primes in that finite set.

\subparagraph*{Why are no parameters needed?}
Because every successful choice of the auxiliary integers gives the right final answer, although a wrong choice can change intermediate relations. When counting prime factors we check the bijections themselves, which certify the equality of sizes. When reading powers, we require one choice of the auxiliary integers and one integer $Y>1$ with $\kappa(pv)=Y\kappa(v)$ for all sufficiently large powers $v$ of $p$. For every fixed choice, $\kappa(p^n)$ divides $C p^{n-1}$ for a fixed positive integer $C$, so every power $Y^j$ divides $C p^{n+j-1}$ for a fixed large $n$, which forces $Y=p$. Then $k$ further steps give the value of $p^k$.

\subparagraph*{Which prime factors of $M$ are unavoidable?}
Exactly the splitting primes. Suppose $p\mid M$. If $R$ splits at $p$, so does every relation definable in $\RR$, even with parameters, whereas the shift on a progression of step prime to $p$ has infinitely many sections at $p$. If $R$ does not split at $p$, pumping a block of base-$p$ digits gives tuples on which multiplying some entries by a fixed power of $p$ changes whether the tuple lies in $R$. We measure the least size of the remaining entries in such tuples. Along a suitable sequence of powers of $p$ this minimum is an affine function, and the ratio of successive differences cancels its constant term and gives the internal values of the powers of $p$.

\subsection{Related work}\label{sec:related}
Presburger arithmetic admits quantifier elimination with congruences \cite{Presburger,Cooper}, and prime factorisation identifies $(D,\times)$ with the finitely supported sequences of natural numbers under coordinatewise addition \cite{Skolem,Most,FV}. See \cite{FR} for complexity bounds and \cite{Ceg,Stone,Kamin} for the sets definable from multiplication. Expansions of multiplication were studied one relation at a time: Maurin proved decidability when order is restricted to the primes \cite{Maurin}, and Bès and Richard obtained undecidability for related expansions \cite{BR}. See also the survey \cite{BesSurvey}.

\subparagraph*{Defining addition from multiplication.}
Robinson did this with successor \cite{Robinson}, and Korec with the undirected neighbour relation \cite{Korec,KorecQuad}, \cite[item 2.5]{KorecList}. Korec's argument for an affine map $y=ax+b$ with $a,b\ge1$ \cite[item 2.15]{KorecList} adapts to $D$ (Appendix~\ref{app:sharp}). It identifies $b$ as the unique $x$ with $x\mid ax+b$ that every other such $x$ divides, which fails already for $y=x+2\lor y=x+3$. Corollary~\ref{parallelthm} needs no such identity and allows the shifted line to lie inside a much larger relation.

\subparagraph*{Expanding addition.}
By Conant \cite[Theorem~2.4]{Conant}, with parameters a Presburger relation added to $(\mathbb Z,+)$ is either definable there or defines order and hence every Presburger relation. Over multiplication there are intermediate cases, decidable ones from $\CC$ and undecidable ones without ordinary addition (Table~\ref{tab:cases}). With two distinct primes $p,q$ as parameters, multiplication defines their sets of powers. Each set separately preserves the decidability of Presburger arithmetic \cite{BHMV}, but together they give undecidability \cite{HS}, and Bès \cite{BesBuchi} proved a related result for expansions of Büchi arithmetic. Nieuwveld recently showed unconditionally that the set of primes gives undecidability \cite{Nieuwveld}. For multiplication, individually decidable expansions by uniformly presented Presburger predicates can be combined (Corollary~\ref{largest}). Elgot and Rabin asked whether maximal decidable structures exist \cite{ElgotRabin}, which is open for first-order logic \cite{BesRabinovich}. Among expansions of $(D,\times)$ by Presburger relations, Corollary~\ref{largest} gives a largest decidable one, interdefinable with $\MM$. Brown and Konieczny \cite[Question 1.4]{BK} ask about multiplication on the integers with rounded functions of superlinear growth, which are not Presburger.

\subparagraph*{Counting prime factors.}
Woods's method for coprimality and successor \cite{Woods,CRW} was developed by Jacobsen \cite{Jacobsen}. With coprimality as base relation on $\N$, he obtains undecidability for absolute values of integer polynomials with at least two nonzero coefficients and for $n\mapsto\lfloor an/b\rfloor$ with coprime $a\ge1$, $b\ge2$ \cite[Propositions 1.8 and 1.16]{Jacobsen}, and arithmetic on counts of prime divisors for $n\mapsto |a_1n+a_0|$ with $a_1a_0\ne0$ and the above floor maps \cite[Remark 2.6]{Jacobsen}. We extend this counting method to unions of partial affine graphs and use multiplication to recover numerical values.

\subparagraph*{Automatic structures and definability tests.}
Automatic presentations go back to Hodgson \cite{Hodgson} and Khoussainov and Nerode \cite{KN}. We adapt the prime-exponent trees for multiplication of Blumensath \cite[Theorem 5.29 and the following example]{Blum} (see also \cite{BG00,BG,BGR}). The Cobham--Semenov theorem characterises Presburger relations by recognisability in two multiplicatively independent bases \cite{Cobham,Semenov77,BHMV}. Muchnik \cite{Muchnik} and Leroux \cite{Leroux} gave tests for Presburger definability, and Choffrut \cite{Choffrut} studied definability in weaker additive logics. Monadic decomposition \cite{Libkin,VBNB,Hague,Ganardi} asks for Boolean combinations of unary tests, which have finitely many distinct fibres, whereas $y=2x$ belongs to $\CC$ and has infinitely many. Compare also Conant's recursion on fibres \cite[Proposition 7.6]{Conant}.

\subparagraph*{What is new.}
As in \cite[Definition 2]{KorecList} and \cite[Definitions 4.1--4.2]{CR99}, we distinguish interpretation from definition. Section~\ref{sec:support} interprets arithmetic on a quotient. Sections~\ref{sec:counting}--\ref{sec:reading} define it on a progression, and Section~\ref{sec:least-step} determines when ordinary addition is definable. For an arbitrary Presburger input even a useful affine graph may be hidden in a union. We extract such a union, read numerical values from the growth of class counts and find the least step via minimal witnesses. Lemma~\ref{lem:guess} removes the auxiliary parameters. The cover, splitting and divisor-profile tests decide the three recognition problems.

\section{Preliminaries}\label{sec:prelim}
After quantifier elimination \cite{Presburger,Cooper}, a Presburger formula is a Boolean combination of linear inequalities and congruences with fixed integer coefficients and positive moduli. By Ginsburg and Spanier \cite{GS}, each Presburger relation is also effectively \emph{semilinear}, that is, a finite union of linear sets $\{u+\lambda_1v_1+\cdots+\lambda_hv_h:\lambda_1,\ldots,\lambda_h\in\N\}$. The base $u$ has positive coordinates for relations on $D$, and the generators $v_j$ have nonnegative integer coordinates.

In $\RR$, $1$ is the unique $u$ with $u^2=u$, and divisibility, coprimality and primality are definable. For fixed $e$ and $m$, the power $x^e$ is an $e$-fold product and the counting quantifier $\exists^{>m}y$, ``there are more than $m$ distinct $y$'', is first-order. With parameters, $x\ge T$ is definable for each fixed $T$, as $x\notin\{1,\ldots,T-1\}$.

For a prime $p$ let $\nu_p(x)$ be the exponent of $p$ in $x$ and $\ppart xp=p^{\nu_p(x)}$ the $p$-part, which is $1$ if $p\nmid x$. Let $\supp(x)$ be the set of prime divisors of $x$ and $\omega(x)=|\supp(x)|$. Every finite set of primes is the support of its product, so quantification over finite sets of primes is quantification over positive integers. For a rational $q=u/v>0$ put $\nu_p(q)=\nu_p(u)-\nu_p(v)$.

We write $U_N$ for the group of invertible residues (units) modulo $N$, of order $\varphi(N)$ with $\varphi(1)=1$, and $w^{\varphi(N)}\equiv1\bmod N$ for $w$ coprime to $N$. We use the Chinese remainder theorem, and Dirichlet's theorem that every class $a\bmod N$ with $\gcd(a,N)=1$ contains infinitely many primes. For a rational $q$ whose denominator is coprime to $N$, $q\bmod N$ is the residue of the numerator times the inverse of the denominator.

\begin{lemma}[Infinitude test]\label{inftest}
In any expansion of $(D,\times)$, write $\Inf_u\psi(u)$ for $\forall b\,\exists u\,(\psi(u)\land u\nmid b)$. Then $\Inf_u\psi(u)$ holds exactly when $\psi$ has infinitely many solutions. Similarly, $\forall b\,\exists\bar x\,(F(\bar x)\land\bigwedge_{i\in I}x_i\nmid b)$ holds exactly when, for every bound, some tuple of $F$ has all coordinates in $I$ above it.
\end{lemma}
\begin{proof}
Entries larger than $b$ do not divide $b$. Conversely, given a bound $B$ take $b=B!$, which every number up to $B$ divides.
\end{proof}

\section{The decidable side}\label{sec:decidable}
This section proves (i)$\Rightarrow$(ii), (ii)$\Rightarrow$(iii), (i)$\Rightarrow$(iv) and (i)$\Rightarrow$(v) of Theorem~\ref{dich}. Both kinds of test in Definition~\ref{class} are Presburger, since $(D,+)$ defines order, constants and congruences. Conversely $\MM$ expresses $ax_i=bx_j$ by $\exists u,v\,(u\in\{a\}\land v\in\{b\}\land ux_i=vx_j)$. Thus every relation in $\CC$ is definable in both structures, whereas some $\RR$ define no integer but $1$.

Every permutation $\pi$ of the primes induces an automorphism $\hat\pi$ of $(D,\times)$ by $\hat\pi(\prod_pp^{e_p})=\prod_p\pi(p)^{e_p}$, and every automorphism of $(D,\times)$ arises in this way.

\begin{definition}[Colouring of a formula]\label{colourdef}
Let $\varphi$ be a formula of $\MM$ or a $\CC$-description, and let $Q$ be the least common multiple of the periods of its predicates ($Q=1$ if there are none). An \emph{exception} of a predicate $U$ with threshold $T$ and period $P$ is a number $c<T$ whose membership in $U$ differs from that of the numbers $n\ge T$ with $n\equiv c\bmod P$. The \emph{special} primes of $\varphi$ are the prime divisors of $Q$, of the exceptions and of the coefficients of ratio tests. They form a finite set $S$, which we may enlarge. Each special prime has its own colour, and each remaining prime $p$ is \emph{ordinary}, with colour $p\bmod Q$.
\end{definition}

By Dirichlet's theorem every unit modulo $Q$ is the colour of infinitely many primes.

\begin{restatable}[Colour invariance]{lemma}{rsColour}\label{lem:colour}
If $\pi$ fixes every special prime of $\varphi$ and preserves the colour of every ordinary prime, then $\varphi(\bar x)\leftrightarrow\varphi(\hat\pi\bar x)$ for all $\bar x$\proofin{Appendix~\ref{app:symm}}.
\end{restatable}

For $R\in\CC$, pair off infinitely many ordinary primes of one colour of a $\CC$-description. Exchanging the primes in any set of pairs gives $2^{\aleph_0}$ automorphisms of $\RR$ by Lemma~\ref{lem:colour}, and there are no more, as each graph is a subset of the countable set $D^2$.

\begin{restatable}{proposition}{rsTree}\label{tree-prop}
For every finite list of relations in $\CC$, the expansion of $(D,\times)$ by them has an injective tree-automatic presentation, computable from their $\CC$-descriptions.
\end{restatable}

We adapt the prime-exponent trees for multiplication \cite[Theorem 5.29 and the following example]{Blum}, \cite[Example 1.3.9(ii)]{BGR}, which write each exponent in binary. To test congruences without computing primes, we arrange the primes in a grid. For a common modulus $q$ of the descriptions, row $0$ holds the prime divisors of $q$, and each later row holds the next prime of every unit class modulo $q$, one per column, so the column of a prime determines its residue (Appendix~\ref{app:tree}).

\begin{corollary}\label{Mdecision}
The theory of $\MM$ is decidable, and so is equivalence of formulas of $\MM$.
\end{corollary}
\begin{proof}
A sentence uses only finitely many predicates, so Proposition~\ref{tree-prop} and \cite{BG} apply.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{largest}]
If $\mathcal F\subseteq\CC$, translate each sentence into $\MM$ by Theorem~\ref{dich} and apply Corollary~\ref{Mdecision}. Otherwise Theorem~\ref{failure}, applied to one $R\in\mathcal F\setminus\CC$, reduces true arithmetic to the theory, and substituting the defining formulas gives the reverse reduction. For the largest decidable expansion use as names all Presburger formulas passing the test in Theorem~\ref{dich}, allowing several names for one relation.
\end{proof}

\section{Deciding membership in \texorpdfstring{$\CC$}{C}}\label{sec:membership}
This section decides condition (i) of Theorem~\ref{dich}. For $d=0$ we decide the input sentence. Otherwise write the input as $R(\bar z,n)$ with $\bar z=(z_1,\ldots,z_{d-1})$, and put $z_0=1$, so that equations $bn=az_0$ express constants. Let the \emph{fibre period} $P$ be a common multiple of the congruence moduli in a quantifier-free description of $R$ (or $1$). For fixed $\bar z$ the inequalities have constant truth values for large $n$. So the \emph{eventual answers}
\[
  \evr Rr(\bar z)\ \Longleftrightarrow\
  \exists h\ \forall n\ \big((n\ge h\land n\equiv r\bmod P)\to R(\bar z,n)\big)\qquad(0\le r<P)
\]
describe each fibre far out, and we put $\ev R(\bar z,n)\Leftrightarrow\evr R{n\bmod P}(\bar z)$ and $E=R\triangle\ev R$. Thus $R=\ev R\triangle E$, every fibre of $E$ is finite, and $\ev R\in\CC$ whenever every $\evr Rr\in\CC$.

\begin{definition}[Cover]\label{coverdef}
A \emph{cover} of $E(\bar z,n)$ is a finite list of equations $bn=az_i$ with $a,b\in D$ and $0\le i<d$ such that every tuple of $E$ satisfies one of them. Comparisons $an=bn$ are first replaced by their constant truth values.
\end{definition}

\begin{lemma}[Covers in $\CC$]\label{cover}
Every relation in $\CC_d$ with finite fibres in $n$ has a cover.
\end{lemma}
\begin{proof}
List the ratio tests involving $n$ and the equations $n=c$ for all $c$ below the thresholds of the unary tests on $n$. For fixed $\bar z$, off this list every comparison involving $n$ is false and every unary test on $n$ depends only on $n$ modulo a common period, so one accepted point off the list would give infinitely many.
\end{proof}

\begin{restatable}[Testing for a cover]{proposition}{rsCoverTest}\label{covertest}
A Presburger relation has a cover if and only if, on every linear set of some, equivalently every, semilinear decomposition, the last coordinate is constant or proportional to an earlier coordinate. This is decidable, and a cover can be computed\proofin{Appendix~\ref{app:cover}}.
\end{restatable}

For an equation $bn=az_i$ of a cover, the \emph{restriction} $\restr E{a,b,i}(\bar z)\Leftrightarrow\exists n\,(bn=az_i\land E(\bar z,n))$ has arity $d-1$. Since $bn=az_i$ has at most one solution $n$,
\begin{equation}\label{reconstruct}
 E(\bar z,n)\ \Longleftrightarrow\ \bigvee_{(a,b,i)\ \text{on the cover}}\big(bn=az_i\land\restr E{a,b,i}(\bar z)\big).
\end{equation}

\begin{algorithm}[t]
\caption{The cover test $\mathrm{CT}(\varphi)$}\label{alg:cover}
\small
\begin{tabular}{@{}r@{\quad}>{\raggedright\arraybackslash}p{.925\linewidth}@{}}
\toprule
\multicolumn{2}{@{}l}{\textbf{Input}\quad A Presburger formula $\varphi$ defining $R\subseteq D^d$ (a sentence if $d=0$).}\\
\multicolumn{2}{@{}l}{\textbf{Output}\quad A $\CC$-description of $R$, or \emph{reject} if $R\notin\CC$.}\\
\midrule
1 & \textbf{If} $d=0$ \textbf{return} the truth value of $\varphi$. Otherwise write the variables as $(\bar z,n)$.\\
2 & Compute a fibre period $P$ and the formulas $\evr Rr$ for $0\le r<P$.\\
3 & Set $\ev R=\bigvee_r(n\equiv r\bmod P\land\evr Rr)$ and $E=R\triangle\ev R$.\\
4 & Compute a semilinear decomposition of $E$. \textbf{Reject} if on some linear set $n$ is nonconstant and proportional to no earlier coordinate.\\
5 & Take one covering equation per linear set (Proposition~\ref{covertest}), giving a list $\Lambda$.\\
6 & Call $\mathrm{CT}$ on each $\evr Rr$ and each $\restr E{a,b,i}$ for $(a,b,i)\in\Lambda$. \textbf{Reject} if any call rejects.\\
7 & With the returned descriptions $\tau_r$ and $\rho_{a,b,i}$, \textbf{return}\\
  & $\big[\bigvee_r(n\equiv r\bmod P\land\tau_r)\big]\triangle
       \big[\bigvee_{(a,b,i)\in\Lambda}(bn=az_i\land\rho_{a,b,i})\big]$.\\
\bottomrule
\end{tabular}
\end{algorithm}

\begin{theorem}[Correctness of the cover test]\label{thm:covertest}
On every Presburger formula defining $R\subseteq D^d$, Algorithm~\ref{alg:cover} terminates. It accepts if and only if $R\in\CC$, and then returns a $\CC$-description of $R$.
\end{theorem}
\begin{proof}
Recursive calls have arity $d-1$. If all calls accept, the output describes $\ev R\triangle E=R$ by \eqref{reconstruct}. For $i=0$, $bn=a$ is a unary test. Conversely, if $R\in\CC$, then evaluating a $\CC$-description of $R$ along a class modulo a common refinement of $P$ and its own periods shows $\evr Rr\in\CC$, so $E\in\CC$ has a cover by Lemma~\ref{cover}. Substituting $n=az_i/b$, guarded by $b\mid az_i$, keeps every restriction in $\CC$, and induction on $d$ finishes the proof (Appendix~\ref{app:cover}).
\end{proof}

\begin{example}\label{ex:membership}
\emph{Accepted.} For $R(x,y)\Leftrightarrow2x=3y\lor(x\le3\land y\text{ even})$, with $y$ last, $P=2$ and $\ev R\Leftrightarrow(y\text{ even}\land x\le3)$. The exceptional part $2x=3y\land x\ge4$ is the linear set $(6,4)+\N(3,2)$, with cover $3y=2x$ and restriction $3\mid x\land x\ge6$. The output is $(y\text{ even}\land x\in\{1,2,3\})\triangle(3y=2x\land3\mid x\land x\ge6)$.
\emph{Rejected at once.} For $2x=3y+1$ the exceptional part is $(2,1)+\N(3,2)$, on which $y=1+2\lambda$ is neither constant nor proportional to $x=2+3\lambda$.
\emph{Rejected one level later.} For $n=x\land y=x+1$ the cover $n=x$ exists, but its restriction is successor, which has no cover. A test that inspected only the last coordinate would accept.
\end{example}

\section{Prime symmetry}\label{sec:symmetry}
The cover test decides membership in $\CC$. A semantic characterisation, proved in Appendix~\ref{app:symm} from semilinearity and permutations of primes alone, shows directly that it accepts every Presburger relation definable in $\MM$, and Section~\ref{sec:reverse} builds on it.

\begin{restatable}[Prime symmetry]{theorem}{rsSymm}\label{symm}
A Presburger relation belongs to $\CC$ if and only if some finite colouring of the primes makes it invariant under all colour-preserving permutations.
\end{restatable}

Refine the colouring by residues modulo the fibre period, so invariance passes to $\ev R$ and $E$. Outside the finite colour classes, a prime dividing the last coordinate of a tuple of $E$ must divide an earlier one, or exchanging it with fresh primes of its colour gives an infinite fibre. On a linear set with base $(\bar c,b)$, suppose a point $(\bar c+\bar a,b+h)$ avoids $n=b$ and all $c_i n=bz_i$. Then $h>0$ and $hc_i\ne ba_i$. Choose a prime $p$ outside the finite classes with $p\nmid h\prod_i(hc_i-ba_i)$, then $k\ge0$ with $p\mid b+kh$. Since $h(c_i+ka_i)\equiv hc_i-ba_i\bmod p$, this contradicts the preceding observation on the ray $(\bar c+k\bar a,b+kh)$. Thus we have a cover. Give individual colours to primes dividing its coefficients. The restrictions and eventual answers inherit invariance, so induction and \eqref{reconstruct} recover $R$.

\begin{corollary}\label{cor:symm}
A Presburger relation definable in $\MM$ belongs to $\CC$. So the relations definable both in $(D,+)$ and in $\MM$ are exactly those in $\CC$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{symm} to the colouring of the defining formula (Lemma~\ref{lem:colour}).
\end{proof}

\section{Recognising additive relations from multiplication}\label{sec:reverse}
This section proves Theorem~\ref{translation}. Let $\varphi$ be a formula of $\MM$ defining $R$. By Corollary~\ref{cor:symm}, $R$ is Presburger exactly when $R\in\CC$. Enumerating $\CC$-descriptions and testing equivalence would confirm positive instances but never reject a negative one. Instead one sentence of $\MM$ says that finitely many tests, indexed by the divisors of one integer, determine membership.

Let $Q,S$ be as in Definition~\ref{colourdef}. The modulus $Q$ is known, but the periods of a $\CC$-description of $R$ need not divide it: with $2$ given by a singleton predicate, $\exists t\,(x=2t\land t\equiv1\bmod4)$ has $Q=4$ but defines $x\equiv2\bmod8$. We therefore keep $Q$ and vary the divisors by which we divide before taking residues.

\begin{definition}[Divisor profile]\label{profdef}
For $Q,w\in D$, the \emph{profile} of $\bar x\in D^d$ at $w$ records the truth values of
\[
 x_i=a,\qquad
 \exists t\,(x_i=at\land t\equiv r\bmod Q),\qquad
 ax_i=bx_j
\]
for all $1\le i,j\le d$, $a,b\mid w$ and $0\le r<Q$. Write $\bar x\sim_w^Q\bar y$ if $\bar x$ and $\bar y$ have the same profile. The middle tests say whether $a\mid x_i$ and, if so, give the residue of $x_i/a$ modulo $Q$.
\end{definition}

For $Q=w=6$ the pairs $(10,15)$ and $(22,33)$ have the same profile: dividing the first entries by $2$ gives $5$ and $11$, which agree modulo $6$, and both pairs satisfy $3x_1=2x_2$. The pair $(14,21)$ differs, since $14/2=7\not\equiv5\bmod6$. No $w$ captures primality: distinct primes $\ell,\ell'>w$ congruent to $1$ modulo $Q$ give $\ell\sim_w^Q\ell\ell'$.

\begin{lemma}[Profile lemma]\label{proflemma}
For fixed $Q$ and $w$ there are finitely many profile classes, and each belongs to $\CC$. If $w\mid W$, equal profiles at $W$ imply equal profiles at $w$. A permutation of the primes that fixes the prime divisors of $w$ and preserves residues modulo $Q$ preserves the profile at $w$.
\end{lemma}
\begin{proof}
The middle test says $x_i\equiv ar\bmod aQ$, a periodic unary test, and the others are singleton and ratio tests. So each class is a Boolean combination of finitely many tests allowed in $\CC$-descriptions. The tests at $w$ are among those at $W$. The permutation fixes every divisor of $w$ and preserves products and residues modulo $Q$.
\end{proof}

\begin{theorem}[Bounded description]\label{profthm}
For $R$ defined by $\varphi$ as above, $R$ is Presburger if and only if
\begin{equation}\label{prof-test}
 \exists w\ \forall\bar x,\bar y\ \bigl(\bar x\sim_w^Q\bar y\ \to\
   (\varphi(\bar x)\leftrightarrow\varphi(\bar y))\bigr).
\end{equation}
This is decidable, and on success one can compute such a $w$ and a $\CC$-description of $R$.
\end{theorem}

\subparagraph*{Sufficiency and effectiveness.}
For any $w$ as in \eqref{prof-test}, $R$ is a union of profile classes, hence belongs to $\CC$ by Lemma~\ref{proflemma}. Although $w$ has unboundedly many divisors, \eqref{prof-test} is a single sentence of $\MM$: within the antecedent $\bar x\sim_w^Q\bar y$ quantify $a,b$ universally subject to $a\mid w$ and $b\mid w$, which multiplication expresses, and use the unary predicates $t\equiv r\bmod Q$ of $\MM$. Only the indices and residues $r$ require finite conjunctions. Thus the sentence has fixed length once $\varphi$ and $Q$ are given. Corollary~\ref{Mdecision} decides this sentence. Only after a positive answer do we try $w=1,2,\ldots$ until the universal condition holds. We then keep the profile classes that meet $R$, again by Corollary~\ref{Mdecision}, and their union is a $\CC$-description of $R$.

\subparagraph*{Necessity.}
We prove a slightly stronger statement, which Appendix~\ref{app:pure} also uses.

\begin{restatable}[Necessity]{lemma}{rsNecessity}\label{necessity}
Let $Q\in D$ and let $S$ be a finite set of primes containing the prime divisors of $Q$. Suppose that a Presburger relation $R$ is invariant under all permutations of the primes that fix $S$ pointwise and preserve residues modulo $Q$. Then some $w$ with $\supp(w)\subseteq S$ satisfies $\bar x\sim_w^Q\bar y\Rightarrow(R(\bar x)\leftrightarrow R(\bar y))$ for all $\bar x,\bar y$.
\end{restatable}

\subparagraph*{Idea of the proof.}
Fix a $\CC$-description $\delta$ by Theorem~\ref{symm}. Let $W$ be a sufficiently large factorial divisible by $Q$ and all periods of $\delta$, and take $w$ to be its part supported on $S$. After renaming small primes outside $S$, equal profiles at $w$ force agreement on small values and ratio tests. Group indices by $y_i/x_i$. Every true ratio test joins indices in the same group. Leave the group with quotient $1$ fixed. In every other group all entries exceed the thresholds.

For each remaining group, Appendix~\ref{app:necessity} finds a fresh prime $b\equiv1\bmod Q$ with $bx_i\equiv y_i\bmod W$ throughout the group. First multiply that group by a different fresh prime $b'\equiv1\bmod W$. This preserves $\delta$. Then exchange $b'$ with $b$, preserving $R$ by hypothesis. Choose both primes larger than every current entry times every coefficient, so no ratio test across groups becomes true. Repeating this leaves all tests in agreement with $\bar y$ (Example~\ref{ex:necessity}).

\subparagraph*{Proof of Theorems~\ref{profthm} and~\ref{translation}.}
Lemma~\ref{lem:colour} gives the invariance required by Lemma~\ref{necessity}, which proves necessity in Theorem~\ref{profthm}. With Corollary~\ref{cor:symm} this proves Theorem~\ref{translation}. Section~\ref{sec:decidable} turns the computed $\CC$-description into an additive formula.

\section{From exceptions to a union of lines}\label{sec:extraction}
From here to the end of Section~\ref{sec:least-step} we assume that the cover test rejects $R$. We define in $\RR$ a family $L(\aux;t,y)$ of binary relations. At a computed tuple $\auxint$ the relation has boundedly many outputs per input and no cover. On large inputs it consists of lines restricted to residue classes. One has positive slope and nonzero intercept.

\subparagraph*{Auxiliary integers.}
The construction uses integers computed from the input: periods, residue representatives, coefficients and coordinates fixed when taking sections. To use them in $\RR$ before we know how to define them, we introduce free \emph{auxiliary variables} $\aux$, whose computed tuple $\auxint$ is the \emph{intended value}. Fixed exponents and counting bounds only specify formula lengths. We mark assertions that hold for every fixed choice of $\aux$ by \every\ and those for the intended choice by \intended. Finally we quantify over the auxiliary variables.

\begin{lemma}[Guessed auxiliary integers]\label{lem:guess}
Suppose $G'\subseteq G\subseteq D^d$ and $\varphi(\bar g;\bar x)$ is parameter-free in $\RR$. If every guess $\bar g$ accepts only tuples from $G$ and each tuple in $G'$ is accepted by some guess, then $\exists\bar g\,\varphi(\bar g;\bar x)$ defines a relation between $G'$ and $G$ under inclusion. In particular it defines $G$ when $G'=G$.
\end{lemma}

Table~\ref{tab:tiers} tracks the two obligations. The witnesses for $G'$ use $\auxint$ and further choices. For counting we have $G'=G$.

\begin{table}[t]
\small\centering
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.37\linewidth}>{\raggedright\arraybackslash}p{.35\linewidth}@{}}
\toprule
\textbf{Construction} & \every\ \textbf{every fixed choice} & \intended\ \textbf{computed choice}\\
\midrule
Tails (Lem.~\ref{change}) & Presburger test & correct eventual answer\\
Lines (Thm.~\ref{extraction-thm}) & finite list, possibly empty & an active line with $A_iB_i\ne0$\\
Counting (Prop.~\ref{omega}) & bijections certify sizes & witnesses exist off a finite set\\
Powers (Sec.~\ref{sec:counting}) & count divides a group order & eventual factor $p$ for $p\nmid M$\\
Reading (Thm.~\ref{readthm}) & correct whenever it succeeds & succeeds on powers of $p\nmid M$\\
Least step (Sec.~\ref{sec:minima}) & correct whenever it succeeds & succeeds on powers of nonsplitting $p\mid M$\\
\bottomrule
\end{tabular}
\caption{Why quantifying over the auxiliary integers is safe.}\label{tab:tiers}
\end{table}

\begin{theorem}[Extraction]\label{extraction-thm}
From a rejected $R$ we can compute a parameter-free formula $L(\aux;t,y)$ of $\RR$ and a tuple $\auxint$ of positive integers with the following properties.

\noindent\every\ For fixed $\aux$, $L$ is Presburger. There are $\QL,\TL\ge1$, finitely many integer triples $(A_j,B_j,d_j)$ with $A_j\ge0$, $d_j\ge1$, and index sets $J_r$ for $r\in\Z/\QL\Z$ such that for $t\ge\TL$
\begin{equation}\label{linesformula}
 L(\aux;t,y)\ \Longleftrightarrow\ \bigvee_{j\in J_{t\bmod\QL}} y=\frac{A_jt+B_j}{d_j},
\end{equation}
with every displayed value a positive integer. All $J_r$ may be empty.

\noindent\intended\ For $\auxint$ these data are computable and some $i\in J_r$ satisfies $A_i>0$ and $B_i\ne0$.
\end{theorem}

The data may depend on $\aux$. We call line $j$ \emph{active} on class $r$ if $j\in J_r$. The formula sees only the union of the active lines, not the individual lines.

\subparagraph*{Finding the exceptions.} The eventual answers of Section~\ref{sec:membership} compare $n$ with a threshold, a comparison that we cannot assume $\RR$ defines. We replace it by an infinitude test along a residue class, with an exponent fixed when the formula is built.

\begin{restatable}[Eventual answers]{lemma}{rsChange}\label{change}
Let $F(\bar z,n)$ be a Presburger relation and $P,e\ge1$ fixed integers. With $\Inf$ as in Lemma~\ref{inftest}, the test
\begin{equation}\label{tail-formula}
  \Inf_w\big(\gcd(w,P)=1\land F(\bar z,nw^e)\big)
\end{equation}
defines a Presburger relation. If $P$ is a fibre period of $F$ and $\varphi(P)\mid e$ (e.g.\ $e=P!$), it defines $\ev F(\bar z,n)$\proofin{Appendix~\ref{app:extraction}}.
\end{restatable}
Fix $e$ as the factorial of the computed period. For an arbitrary guess of $P$ only Presburger definability matters. For the intended $P$ the test gives the correct tail and its symmetric difference with $F$ isolates the exceptions.
\begin{restatable}[A binary exception relation]{proposition}{rsReduce}\label{reduce}
We can compute $E(\aux;x,y)$ in $\RR$ and $\auxint$ such that \every\ $E$ is Presburger, and \intended\ its fibres in $y$ are finite and it has no cover.
\end{restatable}
The proof (Appendix~\ref{app:extraction}) follows a rejecting branch of Algorithm~\ref{alg:cover}, using \eqref{tail-formula} for the eventual answers and restrictions as in \eqref{reconstruct}, until line~4 finds an exceptional part $E(\bar z,x,y)$ with finite fibres in $y$ and no cover. While $\bar z$ is nonempty, we either fix $\bar z$ or delete finitely many ratios and project $x$ away. The difficulty is keeping the projected fibres finite.

\subparagraph*{Where can the answer change?}
After eliminating quantifiers, take a common multiple $q\ge1$ of the congruence moduli. If replacing $y$ by $y+q$ changes the answer, some inequality $cy+H(\bar z,x)\ge0$ with $c\ne0$ changes truth value, and its left side then takes one of at most $|c|q$ integer values. So every such point satisfies one of finitely many \emph{change equations}
\[
 d y=a x+b(\bar z),\qquad d>0,
\]
with integer coefficients and $b$ affine. Their slopes $a/d$ do not depend on $\bar z$.

\subparagraph*{Why projection keeps the fibres finite.}
For each change equation with $a>0$, mark the points on $dy=ax$. If the section at $\bar z$ has a cover, each unmarked point above its constants lies on a ratio $y=rx$ of it, and either $(x,y+q)$ lies on another ratio $r'$, so $(r'-r)x=q$, or a change equation gives $(dr-a)x=b(\bar z)$ with $dr\ne a$. Each choice of $r'$ or equation fixes $x$, so the unmarked $y$ are bounded. If they are unbounded at some $\bar z$, as for $y=z+x$ at $z=1$, the section there has no cover and we fix $\bar z$. Otherwise deleting the marked points and projecting $x$ away keeps the fibres finite, and a cover of the projection with the deleted ratios would cover $E$. The formula follows the branch chosen with the intended data for every guess.

\subparagraph*{Bounding the fibres.}
For the resulting binary relation write $E_t=\{z:E(\aux;t,z)\}$ for row $t$. Compare rows using the \emph{same} $\aux$ in both. For $q\ge1$, call $z$ a \emph{change} of row $t$ if exactly one of $z,z+q$ belongs to $E_t$.

\begin{restatable}[Changes in finite fibres]{lemma}{rsChanges}\label{changes}
For a binary Presburger relation with finite rows we can compute $q,A,B\ge1$ and $k\ge0$ such that $|E_t\triangle E_{t+q}|\le k$ for all large $t$. Each row has at most $B$ changes, and at each $z\ge A$ at most $B$ rows change\proofin{Appendix~\ref{app:extraction}}.
\end{restatable}

\begin{restatable}[Bounded fibres]{lemma}{rsThin}\label{thin}
From $E,\auxint$ in Proposition~\ref{reduce} we can compute $L(\aux;t,y)$ and $\beta\ge1$ such that \every\ $L$ is Presburger with at most $\beta$ outputs per input, and \intended\ $L$ has no cover\proofin{Appendix~\ref{app:extraction}}.
\end{restatable}
Apply Lemma~\ref{changes} at $\auxint$ and put $K=k+1$. If infinitely many rows have more than $A+KB$ elements, a Presburger property, compare rows by $\Prov(t,y)\Leftrightarrow |E_t\triangle E_y|\le k$ and put $\beta=BK(K+1)$. Otherwise the row sizes are bounded, and we take $\Prov=E$ with such a bound $\beta$. In both cases put
\[
 L(\aux;t,y)\ \Longleftrightarrow\ \Prov(t,y)\ \land\ |\{u:\Prov(t,u)\}|\le\beta .
\]
The size test is needed even for the intended guess. If $E_t=\{1,\ldots,t\}$ for even $t$ and $\varnothing$ otherwise, each odd row matches infinitely many others. In a long row $E_t$, take the last full block $s,s+q,\ldots,s+(K-1)q$ with $s\ge A$. Each of the next $K$ disjoint blocks has a hole. A row within distance $k<K$ retains a point and a hole, so it changes somewhere in these $K(K+1)$ positions. By Lemma~\ref{changes} at most $B$ rows change per position. Infinitely many pairs $(t,t+q)$ survive, ruling out a cover (Appendix~\ref{app:extraction}).

\begin{restatable}[Lines from bounded fibres]{proposition}{rsAffFamily}\label{afffamily}
Every Presburger binary relation with uniformly bounded fibres has the form \eqref{linesformula} on a tail. If it has no cover, some active line has positive slope and nonzero intercept\proofin{Appendix~\ref{app:extraction}}.
\end{restatable}

Applying Proposition~\ref{afffamily} to Lemma~\ref{thin} proves Theorem~\ref{extraction-thm}.

\begin{example}\label{ex:running}
For $R_\le(x,y)\Leftrightarrow y\le x$ the eventual part is empty, and no finite list of lines covers the $x$ points of the fibre at $x$. We can take $E=R_\le$ without auxiliary integers. Here $|E_t\triangle E_y|=|t-y|$, so $q=k=1$, $A=B=1$ and $\beta=6$. The outputs for $t\ge2$ are $t-1,t,t+1$. We follow this example through the construction, although $R_\le$ defines successor directly.
\end{example}

\section{Arithmetic on numbers of prime factors}\label{sec:support}
This section interprets arithmetic on the numbers $\omega(x)$ of distinct prime factors, which already gives undecidability (Corollary~\ref{degreecor}). Integers code finite sets of primes, and we compare their sizes through witness primes, one for each matched pair, by the method of Woods \cite{Woods,CRW} in Jacobsen's formulation \cite[Theorem 1.2, Lemmas 1.4, 1.5 and 2.5]{Jacobsen}, applied to the whole union of lines:
\[
\Hit_{\aux}(v,t)\ \Longleftrightarrow\ \exists y\,(L(\aux;t,y)\land v\mid y),
\]
so a hit means that some output at $t$ is divisible by $v$.

\begin{lemma}[Realisation]\label{realisation}
For $\auxint$ we can compute $t_0$ and a finite set $S_*$ of primes such that for every finite set $X$ of primes outside $S_*$ and every $Y\subseteq X$, some prime $\ell$ satisfies
\begin{equation}\label{pattern}
 \{p\in X:\Hit_{\auxint}(p,t_0\ell)\}=Y .
\end{equation}
\end{lemma}
\begin{proof}
By Theorem~\ref{extraction-thm} choose a class $r$ and an $i\in J_r$ with $A_i>0$ and $B_i\ne0$, and take $t_0\ge\TL$ in class $r$. Let $S_*$ contain the prime divisors of
\[
 \QL A_i t_0 |B_i| \prod_{j\in J_r}d_j(A_jt_0+B_j).
\]
Requiring $\ell\equiv1\bmod\QL$ keeps the same lines active at $t_0\ell$. For $p\in Y$ require $\ell\equiv-B_i/(A_it_0)\bmod p$, a unit, which gives a hit on line $i$. For $p\in X\setminus Y$ require $\ell\equiv1\bmod p$, so that every numerator $A_jt_0\ell+B_j$ is nonzero modulo $p$, as at $t_0$. Since every $d_j$ with $j\in J_r$ is invertible modulo every $p\in X$, the numerators decide which outputs $p$ divides. The Chinese remainder theorem and Dirichlet's theorem give a prime $\ell$ meeting all of them.
\end{proof}

\begin{proposition}[Counting formulas]\label{omega}
There are parameter-free formulas of $\RR$ defining
\[
 \omega(x)=\omega(y),\qquad \omega(x)+\omega(y)=\omega(z),\qquad
 \omega(x)\omega(y)=\omega(z).
\]
\end{proposition}
\begin{proof}
Integers code finite sets of primes by their supports. Guess $\aux$ and $t$, and write $H(p,\ell)$ for $\Hit_{\aux}(p,t\ell)$. We say that $H$ gives a bijection $U\to W$ if $\forall u\in U\,\exists!\ell\in W\,H(u,\ell)$ and $\forall\ell\in W\,\exists!u\in U\,H(u,\ell)$. The formulas check such bijections directly, and only the existence of witnesses uses Lemma~\ref{realisation}.

\emph{Equality.} Remove the intersection from the two supports, and delete exactly $i$ elements from \emph{each} remaining set, for some $0\le i\le k_0=|S_*|$, leaving disjoint sets $U,V$. This uses a finite disjunction of fixed counting tests. Then require a set $W$ such that $H$ gives bijections $U\to W$ and $V\to W$. For any guess these conditions force equal sizes, since the same number of elements was removed on both sides.

Conversely, suppose the sizes agree. After removing the intersection, let $i$ be the larger of the numbers of primes of $S_*$ on the two sides. Delete all these primes, and on the side with fewer of them delete further primes to reach $i$, which equal sizes make possible. Match the remaining sets $U$ and $V$, and for $\auxint,t_0$ realise each matched pair as the exact set of hits on $U\cup V$ by \eqref{pattern}. Different pairs need different witnesses, and their set $W$ works, even for the empty matching. Only the size of $S_*$ enters the formula.

\emph{Sum.} Partition the target support into parts of the two input sizes.

\emph{Product.} By the equality test take disjoint sets $U,V,Z$ of the two input sizes and of the target size, and require one choice of $\aux,t,W$ such that $H$ gives a bijection $Z\to W$ and the relation $((u,v),\ell)\mapsto H(u,\ell)\land H(v,\ell)$ gives a bijection $U\times V\to W$. As $W$ is the same for both, $|Z|=|U||V|$. Conversely, choose the three sets outside $S_*$, match $U\times V$ with $Z$, and select each matched triple $\{u,v,a\}$ exactly by \eqref{pattern}; disjointness makes the witnesses distinct, and an empty product requires $Z=W=\varnothing$.
\end{proof}

In Example~\ref{ex:running} take $t_0=2$ and the line $y=t+1$. Then $S_*=\{2,3\}$ suffices and
\[
 \Hit(p,2\ell)\ \Longleftrightarrow\ p\mid (2\ell-1)(2\ell)(2\ell+1).
\]
For $\omega(35)=\omega(143)$ no deletions are needed. The outputs at $2\cdot83$ are $165,166,167$, selecting $5$ and $11$ among $5,7,11,13$, and those at $2\cdot59$ are $117,118,119$, selecting $7$ and $13$. Thus $W=\{59,83\}$ witnesses the equality.

\subparagraph*{The internal copy.}
Identifying integers with equal $\omega$, Proposition~\ref{omega} defines a copy $\QAr$ of $(\N,+,\times)$ on the classes, since every size occurs for a product of distinct primes. Elements of $D$ are \emph{ambient} and elements of $\QAr$ \emph{internal}, and an internal variable is represented by an ambient $z$ with value $\omega(z)$. Zero is the class of $1$, one the class of any prime, and numerals, order, divisibility and primality of $\QAr$ are defined as usual.

\begin{corollary}\label{degreecor}
For $R\notin\CC$ the theory of $\RR$ is many-one equivalent to true arithmetic.
\end{corollary}
\begin{proof}
Translate a sentence of arithmetic by representatives, unfolding compound terms with the operation graphs. Proposition~\ref{omega} gives the exact graphs on classes, so the translation respects negation as well as quantification. Conversely, restrict to positive integers and replace $R$ by its Presburger definition.
\end{proof}

The translation uses universal quantifiers, so it says nothing about the existential fragment (Section~\ref{sec:open}). The next two sections recover the value of each prime outside a finite set.

\section{Counting classes at a prime power}\label{sec:counting}
To tell the ambient primes apart, we attach to each modulus $v$ a count of classes of primes, and we read a prime $p$ from the growth of this count along the powers of $p$. Fix $\aux$ and omit it from $L$ and $\Hit$. For $v\ge1$ define an equivalence on primes and a count by
\begin{equation}\label{testequiv}
 \ell\equiv_v^L\ell'\ \Longleftrightarrow\
 \forall u\ \big(\Hit(v,\ell u)\leftrightarrow\Hit(v,\ell'u)\big),\qquad
 \cnt v=\text{the number of infinite classes}.
\end{equation}
A \emph{transversal} is a support $\supp(z)$ containing exactly one prime from each infinite class and no other prime. With $r,\ell$ ranging over primes and $I_v(\ell)$ saying, by Lemma~\ref{inftest}, that infinitely many primes are $\equiv_v^L$-equivalent to $\ell$, this reads
\[
 \forall r\,\big(r\mid z\to I_v(r)\big)\land\forall\ell\,\big(I_v(\ell)\to\exists!\,r\,(r\mid z\land r\equiv_v^L\ell)\big),
\]
and then $\omega(z)=\cnt v$, without an order on primes or a counting operator. Lemma~\ref{orbit} shows that there are finitely many infinite classes and at least one, so a transversal exists and represents $\cnt v$ internally. Counting only infinite classes removes the effect of finitely many small inputs. Jacobsen \cite[Lemma 2.18]{Jacobsen} instead matches $\omega$ with the prime-counting function, using coprimality and an order restricted to a set; compare also \cite[Section 5.10]{GR}.

For the data in \eqref{linesformula} put $\DL=\QL\prod_jd_j$. On an active class the hit test for line $j$ is $A_jt+B_j\equiv0\bmod d_jv$, so for $t\ge\TL$, $\Hit(v,t)$ depends only on $t\bmod \DL v$.

\begin{lemma}[Index]\label{orbit}
Let $N$ be any modulus determining $\Hit(v,t)$ for $t\ge\TL$. Let $\Hits_v$ be the set of hit residues modulo $N$, and $\Stab_v=\{g\in U_N:g\Hits_v=\Hits_v\}$ its stabiliser under multiplication by units. Then $\cnt v=[U_N:\Stab_v]$, the number of cosets of this subgroup.
\end{lemma}
\begin{proof}
For a prime $\ell\ge\TL$ not dividing $N$, the residues of $u$ satisfying $\Hit(v,\ell u)$ form $\ell^{-1}\Hits_v$, and two such sets agree exactly when the residues of $\ell$ and $\ell'$ lie in one coset of $\Stab_v$. Each coset contains infinitely many primes by Dirichlet's theorem, and the remaining primes are finitely many.
\end{proof}

Since the cosets of $\Stab_v$ have equal size, $\cnt v$ divides $\varphi(N)$. Taking $N=\DL p^n$ gives, for every $\aux$ and every prime $p$,
\begin{equation}\label{countdiv}
  \cnt{p^n}\mid\varphi(\DL p^n)=\varphi(\DL p)\,p^{n-1}\qquad(n\ge1),
\end{equation}
because each unit modulo $\DL p$ has $p^{n-1}$ unit lifts modulo $\DL p^n$, even when $p\mid\DL$.

\begin{lemma}[One-step growth]\label{factor}
Fix $\aux$, a prime $p$ and $m\ge1$. If an integer $Y>1$ satisfies $\cnt{p^{n+1}}=Y\cnt{p^n}$ for every $n\ge m$, then $Y=p$.
\end{lemma}
\begin{proof}
Put $C=\varphi(\DL p)\,p^{m-1}$. Iterating the equality $C$ times and applying \eqref{countdiv} gives
\[
   Y^C\mid\cnt{p^{m+C}}\mid C p^C.
\]
Write $Y/p=a/b$ in lowest terms. Then $a^C\mid C b^C$, so $a^C\mid C$. Since $2^C>C$, we have $a=1$. Thus $Y\mid p$, and $Y>1$ forces $Y=p$.
\end{proof}

Why test a single step and insist on its repetition? The numbers $2^{\lfloor n/2\rfloor}$ divide $\varphi(2^n)$ and double every two steps, so divisibility alone would allow a wrong two-step factor. A single comparison can fail even for actual counts: for $y=t+1\lor y=t+3$ the counts at $2,4,8,16,32$ are $1,1,2,8,16$. Indeed, for $n\ge2$ a unit stabilising $\{-1,-3\}$ modulo $2^n$ is $1$ or swaps the two points, and multiplication by $3$ swaps them exactly when $9\equiv1\bmod 2^n$.

For $\auxint$ let $M$ be the product of $\QL$ and the absolute values of all nonzero coefficients $A_j,B_j,d_j$ of active lines. Only the prime divisors of $M$ matter below, so we discard repeated prime factors. Thus $M$ depends on the computed description: the two lines of the opening edge example give $M=21$, although $\Delta=7$.

\begin{restatable}[Exact growth]{lemma}{rsGoodRatio}\label{goodratio}
For every prime $p\nmid M$ there is $n_0$ with $\cnt[\auxint]{p^{n+1}}=p\,\cnt[\auxint]{p^n}$ for all $n\ge n_0$.
\end{restatable}
\begin{proof}[Proof sketch]
As $p\nmid M$, the modulus $\QL p^n$ determines the hits, which are the residues $(r,-B_j/A_j\bmod p^n)$ for $j\in J_r$ with $A_j>0$, and horizontal lines give none. Reduction from level $n+1$ to $n$ is eventually bijective on hits. A stabiliser element in its kernel must then fix each hit, the unique lift of its image. The line with $A_iB_i\ne0$ gives a hit with unit second coordinate, forcing the second component of the element to be $1$. Its first component is already $1$, so reduction is injective on stabilisers. Thus the stabiliser orders eventually become constant, while the order of $U_{\QL}\times U_{p^n}$ grows by the factor $p$ at each step (Appendix~\ref{app:extraction}).
\end{proof}

\section{Reading prime powers and defining arithmetic}\label{sec:reading}
This section turns the growth of the counts into a formula that reads the value of a prime power (Theorem~\ref{readthm}), and then the value of every integer coprime to $M$ (Proposition~\ref{valprop}), which proves Theorem~\ref{failure}. Let $\Pow(p,w)$ say that $w\ne1$ and every prime divisor of $w$ is $p$. Once the one-step factor is known, one further comparison reads $w=p^k$ without naming $k$.

\begin{theorem}[Reading]\label{readthm}
There is a parameter-free formula $\Read(p,w,z)$ implying that $p$ is prime, $\Pow(p,w)$ holds and $\omega(z)=w$. For $p\nmid M$ the converse holds.
\end{theorem}
\begin{proof}
Require $p$ prime and $\Pow(p,w)$, so $w=p^k$ for some $k\ge1$. Put $Z=\omega(z)$. Guess $\aux$, a positive power $v_0$ of $p$ and an internal integer $Y>1$, all \emph{once}, before the universal quantifier, and require
\begin{equation}\label{readformula}
\begin{aligned}
  &\forall v\ \big((\Pow(p,v)\land v_0\mid v)\ \to\ \cnt{pv}=Y\cdot\cnt v\big),\\
  &\cnt{v_0w}=Z\cdot\cnt{v_0}.
\end{aligned}
\end{equation}
The arguments of the counts are ambient products, while the counts and the products on the right are internal, using transversals and Proposition~\ref{omega}.

\emph{Soundness.} Write $v_0=p^m$. For any $\aux$ the first line forces $Y=p$ by Lemma~\ref{factor}, and iterating it $k$ times gives $\cnt{v_0w}=p^k\cnt{v_0}$. As $\cnt{v_0}>0$, the second line gives $Z=p^k$.

\emph{Completeness.} For $p\nmid M$ take $\auxint$, $v_0=p^{n_0}$ with $n_0\ge1$ from Lemma~\ref{goodratio}, and $Y=p$ internally. That lemma gives the first line, and $k$ iterations the second with $Z=p^k$. No algorithm for $n_0$ is needed. The formula guesses $v_0$ and checks the whole tail.
\end{proof}

In Example~\ref{ex:running}, $M=1$, the hit residues modulo $p^n$ are $0,\pm1$ with stabiliser $\{\pm1\}$, so $\kappa(p^n)=\varphi(p^n)/2$ for $p^n>2$, and the counts at $2,4,8,16$ are $1,1,2,4$. Starting at $v_0=2$ fails the first line, which would force $Y=\kappa(4)/\kappa(2)=1$. Starting at $v_0=4$ works with $Y=2$, and for $w=4$ the second line gives $Z=\kappa(16)/\kappa(4)=4$.

For $x>0$ let $\mathcal P(x)=\{p^k:p\text{ prime},\,k\ge1,\,p^k\mid x\}$ be the set of prime powers dividing $x$. Membership in $\mathcal P(x)$ is definable in $\RR$, and the same test works internally.

\begin{proposition}[From powers to values]\label{valprop}
Fix $B\ge1$. Suppose a parameter-free test $T(w,W)$ on ambient and internal prime powers implies $w=W$ numerically and succeeds for every equal pair coprime to $B$. Then we can define $\Val_B(x,X)$ without parameters, meaning $x=X$ numerically and $\gcd(x,B)=1$.
\end{proposition}
\begin{proof}
Require $X\ge1$ and $\gcd(X,B)=1$ internally, and require a match under $T$ in $\mathcal P(X)$ for every member of $\mathcal P(x)$, and conversely. Then the two sets coincide numerically, and since a positive integer is the least common multiple of its prime-power divisors, $x=X$, the empty set giving $1$. Conversely, if $x=X$ is coprime to $B$, each prime power has its match.
\end{proof}

For $B=M$ take $T(w,W)$ to be $\exists p\,\Read(p,w,z)$, where $z$ represents $W$, and Theorem~\ref{readthm} gives both hypotheses. Put $\Code(x,Y)\Leftrightarrow\Val_M(x,1+MY)$, with $1+MY$ computed internally. Since $1+MY$ is coprime to $M$, this means exactly that $x=1+MY$. Thus $\exists Y\,\Code(x,Y)$ defines the progression, and $\exists Y,Y'\,(\Code(x,Y)\land\Code(y,Y')\land\Code(z,Y+Y'))$ and its analogue with $YY'$ define its operations.

\begin{restatable}{corollary}{rsCoprime}\label{cor:coprime}
A relation on the integers coprime to $M$ is definable in $\RR$ without parameters if and only if it is arithmetical, that is, definable in $(\N,+,\times)$. In particular each such integer is definable.
\end{restatable}

\subparagraph*{Proof of Theorem~\ref{failure}.}
Theorem~\ref{extraction-thm} gives $L,\auxint$ and hence $M$. The formulas above define arithmetic on $1+M\N$, and by Corollary~\ref{cor:coprime} every integer coprime to $M$ is definable. So every automorphism fixes each such integer, hence each prime $p\nmid M$, and permutes the prime divisors of $M$, so $\lvert\Aut(\RR)\rvert\le\omega(M)!$. Corollary~\ref{degreecor} gives the many-one equivalence, and for the forward reduction we can now replace the operations by their coded graphs and relativise quantifiers to $1+M\N$.

\subparagraph*{Proof of Theorem~\ref{dich}, \textup{(i)--(v)}.}
Section~\ref{sec:decidable} shows that (i) implies (ii)--(v) and gives the injective presentation. Theorem~\ref{thm:covertest} decides (i) and supplies the description. If (i) fails, Theorem~\ref{failure} rules out (iii) by undecidability and (v) by the factorial bound. Then (ii) and (iv) fail too, since each implies (iii), by Corollary~\ref{Mdecision} and \cite{BG}.

\section{The least step}\label{sec:least-step}
This section proves Theorem~\ref{thm:optimal-step} and completes Theorem~\ref{dich}: every splitting prime divides every step, Section~\ref{sec:gaps} tests the prime divisors of $M$, and Section~\ref{sec:minima} reads the missing powers.

\subparagraph*{Why every splitting prime divides every step.}
In the coordinates $(\bar e,\bar u)$ of Section~\ref{sec:results}, splitting at $p$ means that $R$ is a finite union of products of exponent sets and cofactor sets, obtained by grouping the exponent tuples with the same section. Conversely, each section of such a union is a union of some of its cofactor sets.

Splitting passes to every relation definable in $\RR$, even with parameters. Indeed, multiplication adds exponents and multiplies cofactors independently, equality compares both parts, and each parameter has two fixed parts, so atomic formulas define finite unions of products, as in \cite{FV}. Such unions are closed under Boolean operations, and also under projection, since every pair $(e,u)$ with $p\nmid u$ represents an integer, so that an exponent and its cofactor can be projected out independently.

Fixing one addend at $[1]_m$ in the coded addition graph gives the shift of Theorem~\ref{thm:optimal-step}(iii), so (ii) implies (iii). Now let $p\nmid m$. Infinitely many $e>0$ satisfy $p^e\equiv1\bmod m$, and the shift takes $p^e$ to $p^e+m$, which is prime to $p$. So its section at $(e,0)$ contains $(1,p^e+m)$, which is absent from the section at every other $(e',0)$, and the shift does not split at $p$. Hence, if the shift is definable with parameters, every splitting prime of $R$ divides $m$, so (iii) implies (i).

\subparagraph*{Completing Theorem~\ref{dich}.}
Every relation definable in $\MM$ splits at every prime. Indeed, each $U\in\UP$ splits at every prime $p$: once $p^e$ reaches the threshold of $U$, the section at exponent $e$ depends only on $p^e$ modulo the period. The closure argument then applies to every formula of $\MM$. Thus (ii) implies (vi). Conversely, outside $\CC$ every splitting prime divides $M$ by Theorem~\ref{failure} and the shift argument, so there are finitely many. This gives (vi)$\Rightarrow$(i).

It remains to prove Theorem~\ref{thm:optimal-step}(i)$\Rightarrow$(ii). Assume $R\notin\CC$, since otherwise (i) never holds. We need only $M$ and $\Val_M$, which the coding on $1+M\N$ already supplies (Appendix~\ref{app:sharp}).

\subsection{Testing one prime}\label{sec:gaps}
We test each prime $p\mid M$ separately. Let $P$ be a common modulus of the congruences after quantifier elimination in $R$ ($P=1$ if there are none). Two of $1,p,\ldots,p^P$ agree modulo $P$. Taking the difference $h>0$ of their exponents gives $p^{n+h}\equiv p^n\bmod P$ for every $n\ge P$, by multiplication. For a nonempty set $I$ of coordinates, call the entries in $I$ high and those in its complement $J$ low, and let $F_I$ be the Presburger set of tuples on which multiplying just the high entries by $p^h$ changes the truth value of $R$. We measure the gap
\[
 g_I(\bar x)=\min_{i\in I}\nu_p(x_i)-\max\big(\{0\}\cup\{\nu_p(x_j):j\in J\}\big).
\]
For example, take $x=y$ and $z=2x+1$ together. At $p=2$ the tuples $(2^n,2^n,2^{n+1}+1)$ give gap $n$ on $F_{\{1,2\}}$. Scaling $x$ or $y$ alone changes the answer only if $x=y$ before or after scaling, so the gap is then nonpositive, and scaling $z$ alone changes it only for odd $z$. Testing single coordinates would therefore miss the obstruction.

\begin{lemma}[Splitting test]\label{lem:gaps}
$R$ splits at $p$ if and only if $g_I$ is bounded above on $F_I$ for every nonempty $I$. These tests are effective.
\end{lemma}
\begin{proof}
Suppose first that $g_I\le g_0$ on every $F_I$, and sort the exponents of a tuple together with $0$. Across an adjacent gap greater than $g_0+h$, subtract $h$ from the exponents above it, those in a set $I$. The new gap still exceeds $g_0$, so for all cofactors the smaller tuple lies outside $F_I$ and the section is unchanged. Repetition leaves all exponents at most $d(g_0+h)$, so finitely many sections occur. To test the bound, read each $F_I$ by a finite automaton on parallel base-$p$ digits, least significant first, so that the first nonzero digit of $x_i$ is at position $\nu_p(x_i)$. For $n_I$ states, test for a gap exceeding $n_I+1$ (Appendix~\ref{app:sharp}). If no test succeeds take $g_0=\max_I(n_I+1)$.

If a test succeeds, take an accepted word witnessing the gap. A state repeats after all low coordinates have appeared and before any high one has. Pumping the loop $V$ of an accepted word $UVW$ gives accepted words $UV^kW$ for all $k\ge0$, and with $s=|V|$
\begin{equation}\label{eq:loop}
 x_i(k)=c_i p^{sk}\quad(i\in I),\qquad
 \nu_p(x_j(k))=\nu_p(x_j(0))\quad(j\in J),\qquad c_i=x_i(0).
\end{equation}
Scaling changes the section at each $k$, as witnessed by the current cofactors. If there were finitely many sections, fix one separating cofactor tuple $\bar u$ per distinct pair. For each fixed separator the entries are $p^{\nu_p(x_j(0))}u_j$ on $J$ and $p^{\nu_p(c_i)+sk}u_i$ on $I$. Only the latter vary. Scaling by $p^h$ eventually preserves all congruences and the sign of each $Cp^{sk}+C'$. Thus for large $k$ no separator works. For $J=\varnothing$ all original cofactors are fixed, so the same argument rules out such a gap.
\end{proof}

We can now compute $\Delta$ by testing just the primes dividing $M$, and for each of them at which $R$ does not split the test also supplies a set $I$ and a word $UVW$ as in \eqref{eq:loop}.

\subsection{Reading the remaining powers}\label{sec:minima}
Suppose that $p\mid M$ and that $R$ does not split at $p$. We have $J\ne\varnothing$ by Lemma~\ref{lem:gaps} and its proof. We recover the internal value of each positive power of $p$. As an illustration, consider $y=2x+1$ with $M=p=2$ and $h=1$. Doubling $x$ changes the answer precisely at $y=2x+1$ and at $y=4x+1$. Both values are odd, so $\Val_M$ can read them, and the smaller is $\mu(x)=2x+1$. For $w>1$ the constant term cancels in the differences:
\[
 \frac{\mu(vw^2)-\mu(vw)}{\mu(vw)-\mu(v)}=\frac{2vw(w-1)}{2v(w-1)}=w.
\]

\subparagraph*{Keeping the low entries readable by $\Val_M$.}
Replacing the loop $V$ of \eqref{eq:loop} by a suitable power $V^\tau$, we may assume that the low entries also keep their valuations at all other primes dividing $M$ (Appendix~\ref{app:sharp}). Reset $s=|V^\tau|$. Let $a_j$ be the largest divisor of $x_j(0)$ supported on primes dividing $M$. Then $F_I$ has witnesses, for every $n\ge0$, of the form
\[
 x_i=c_i p^{sn}\quad(i\in I),\qquad x_j=a_j u_j,\quad\gcd(u_j,M)=1\quad(j\in J).
\]

\subparagraph*{Measuring a disagreement.}
Guess an ambient prime $p'$ and positive coefficients $c_i,a_j$, and write $\bar x(w,\bar u)$ for the tuple with entries $c_iw$ on $I$ and $a_ju_j$ on $J$. For an internal number $N$ write $u\preccurlyeq N$ if $u$ is coprime to $M$ with internal value at most $N$, that is, $\exists X\,(\Val_M(u,X)\land X\le N)$. Let $\mu(w)=\mu_{p',\bar c,\bar a}(w)$ be the least internal number $N$ for which some $\bar u$ satisfies
\begin{equation}\label{eq:minimum}
 \bigwedge_{j\in J}u_j\preccurlyeq N
 \quad\land\quad
 \big(R(\bar x(w,\bar u))\ \not\leftrightarrow\ R(\bar x(wp'^h,\bar u))\big),
\end{equation}
where $\not\leftrightarrow$ means that the two truth values differ. Thus $\mu(w)$ is the least possible largest cofactor of a witness, found with the internal order, and undefined without a witness.

For \emph{each fixed guess} the numerical graph of $\mu$ on unrestricted $w$ is Presburger, since internal values agree numerically with the cofactors, coprimality with $M$ is periodic and all multipliers are fixed. As $J\ne\varnothing$, every defined minimum is positive. Since $\mu$ is single-valued, Proposition~\ref{afffamily} gives finitely many affine pieces with ultimately periodic domains.

\subparagraph*{Choosing the exponent.}
For $p'=p$ and the computed coefficients, $\mu(p^{sn})$ exists and tends to infinity. Indeed, below any bound only finitely many low tuples occur, and each eventually stops witnessing a disagreement. Let $P_\mu$ be a common period of the domains of the affine pieces for this choice. As in Section~\ref{sec:gaps}, the residues of $p^{sn}$ modulo $P_\mu$ eventually repeat with a computable period $t>0$. Take $\lambda=st$. Then $p^{\lambda n}$ eventually stays in one residue class, so $\mu(p^{\lambda n})=\alpha p^{\lambda n}+\alpha_0$ for all large $n$, with $\alpha>0$.

\subparagraph*{A test valid for every guess.}
For the guesses below write $f(v)=\mu_{p',\bar c,\bar a}(v^\lambda)$. Let $D_f(v,w)$ say that $f(v),f(vw),f(vw^2)$ all exist. To read $w$ as the internal number $Z$, require
\begin{equation}\label{eq:diff}
\begin{aligned}
 &Z>1\ \land\ \exists p',\bar c,\bar a,v_0\ \bigl[\Pow(p',w)\land\Pow(p',v_0)\\
 &\quad{}\land\forall v\,\bigl((\Pow(p',v)\land v_0\mid v)\to \bigl(D_f(v,w)\land f(vw)>f(v)\ \land\\
 &\hspace{37mm} f(vw^2)-f(vw)=Z^\lambda(f(vw)-f(v))\bigr)\bigr)\bigr].
\end{aligned}
\end{equation}
Here $\Pow(p',w)$ forces $p'$ to be prime. The three values are quantified inside the consequent. Differences use internal addition. The guesses are fixed throughout. Given $\Val_M$, only $I,h,\lambda$ enter the formula.

\emph{Completeness.} For a positive power $w$ of $p$, take $p'=p$, the computed coefficients and $v_0$ sufficiently large. Then $f(v)=\alpha v^\lambda+\alpha_0$ throughout the test, so \eqref{eq:diff} holds with $Z=w$.

\emph{Soundness.} Take any successful guess, and put $\theta_n=(v_0 w^n)^\lambda$ and $f_n=f(v_0w^n)=\mu(\theta_n)$. Every $v_0w^n$ is tested, so by \eqref{eq:diff} the increments $f_{n+1}-f_n$ are positive and each is $Z^\lambda$ times the preceding one. Take a common period of the domains of the affine pieces for \emph{this} guess. Since $w>1$, we can choose beyond all thresholds two terms $\theta_n,\theta_{n+\eta}$ with the same residue modulo that period, where $\eta>0$. Multiplying both by $w^{\lambda\eta}$ shows that $\theta_{n+2\eta}$ has the same residue. Since $\mu$ is single-valued, any piece at the first argument gives all three values. Thus
\[
 Z^{\lambda\eta}=\frac{f_{n+2\eta}-f_{n+\eta}}{f_{n+\eta}-f_n}
 =\frac{\theta_{n+2\eta}-\theta_{n+\eta}}{\theta_{n+\eta}-\theta_n}=w^{\lambda\eta}.
\]
The first equality holds because each of the $\eta$ increments in the numerator is $Z^{\lambda\eta}$ times its counterpart in the denominator, and the second cancels the slope of the piece, which is nonzero as $f$ increases. Thus $Z=w$. Why fix the coefficients before $\forall v$? For $z=\max(x+y,2x)$, take $M=h=\lambda=1$ and $p'=w=2$. With arguments $(v,au,z)$ the minimum is $\mu_a(v)=\max(v+a,2v)$ (Appendix~\ref{app:sharp}). Choosing $a=2v$ anew at each $v$ gives $3v,4v,8v$, whose differences read $2$ as $4$.

\subparagraph*{Completing the proof of Theorem~\ref{thm:optimal-step}.}
Apply Proposition~\ref{valprop} again, now with $B=\Delta$. For prime powers $w$ and $W$, let the test be $\Val_M(w,W)$ or one of the tests \eqref{eq:diff} with $Z=W$, one for each nonsplitting prime divisor of $M$, each quantifying its own prime, coefficients and starting power. By soundness every match is correct. For $w=p^k$ coprime to $\Delta$, $\Val_M$ supplies the match if $p\nmid M$, and the test constructed for $p$ supplies it otherwise. This gives $\Val_\Delta$, so each integer coprime to $\Delta$ is definable by its internal numeral.

If $\Delta\mid m$, then $\Val_\Delta(x,1+mY)$ links $Y$ to $[Y]_m$, which gives (ii) as in Section~\ref{sec:reading}. When $\Delta=1$, $\Val_\Delta$ gives every positive integer its internal value, so ordinary addition can be transported directly. Conversely, ordinary addition defines successor, so then (iii) holds for $m=1$ and there is no splitting prime.\hfill$\square$

\section{Examples and sharpness}\label{sec:sharp}
Appendix~\ref{app:sharp} derives the examples from the following observation.

\begin{lemma}[Finite fibres]\label{lem:finfib}
Let $R(x,y)$ have finite fibres in both directions. If $R$ splits at $p$, then for each value of $\nu_p(y)$ only finitely many values of $\nu_p(x)$ occur among the pairs in $R$.
\end{lemma}
\begin{proof}
Otherwise some nonempty section recurs for infinitely many first exponents with the same second exponent, and fixing a cofactor pair there gives infinitely many $x$ for one $y$.
\end{proof}

\begin{restatable}{proposition}{rsEdge}\label{edgeprop}
Let $R_{\leftrightarrow}$ consist of $(7n+2,7n+5)$ and $(7n+5,7n+2)$ for $n\in\N$. In $\mathcal A_{R_{\leftrightarrow}}$ every positive integer is individually definable without parameters. The steps are exactly the multiples of $7$, and successor is undefinable even with parameters.
\end{restatable}

\begin{restatable}{corollary}{rsParallel}\label{parallelthm}
Suppose a binary Presburger relation $R$ has finite fibres in both directions and contains all but finitely many positive solutions of $ax-by=c$ for coprime $a,b\ge1$ and $c\in\Z\setminus\{0\}$. Then $\RR$ defines ordinary addition without parameters.
\end{restatable}

Corollary~\ref{parallelthm} covers $ax-by\in F$ for $a,b\ge1$ and finite $F\subseteq\Z$ containing a nonzero multiple of $\gcd(a,b)$ (cancel the gcd), even after finitely many changes, and bands such as $2x-3y=1\lor 2x\le y\le3x$. The positive pairs of $y=\lfloor ax/b\rfloor$ for coprime $a\ge1$ and $b>1$ also qualify, since $ax-by\in\{0,\ldots,b-1\}$.

\begin{restatable}{proposition}{rsAttained}\label{attained}
For squarefree $b>1$, let $R_b(x,y)$ mean $x\equiv1\bmod b$ and $y=x+b$. Then $\Delta=b$ and $\Aut(\mathcal A_{R_b})$ is the full symmetric group on the prime divisors of $b$.
\end{restatable}

\section{Open problems}\label{sec:open}
\emph{Existential fragment.} Which $\RR$ have decidable existential theory? Outside $\CC$, successor gives undecidability \cite{Mati} and order gives decidability \cite[Theorem~5.7]{KZ05} (Appendix~\ref{app:sharp}).

\emph{Complexity.} Our cover test eliminates Presburger quantifiers at each recursion level, and the converse test uses tree automata. How hard are membership in $\CC$, the least-step problem and converse translation? Presburger truth reduces to membership via $\theta\mapsto(\theta\land y=2x)\lor(\neg\theta\land y=x+1)$.

\emph{Coprimality.} For which Presburger $R$ is the theory of $(D,\perp,R)$ decidable, where $x\perp y$ means $\gcd(x,y)=1$ \cite{Jacobsen}? Definability of arithmetic here for successor is Robinson's question, equivalent to the Erd\H{o}s--Woods conjecture \cite[Theorem~51]{BesSurvey}.

\emph{Other monoids.} Is there a similar classification for multiplication on $\mathbb Z$, $\mathbb F_q[t]$ or rings of integers with predicates definable from addition?

\section*{Status of this draft and use of AI}
The main purpose of posting this draft is to establish a time stamp for the claims and results it contains. The authors directed the research and contributed substantially to the development of the mathematical ideas and proofs. Working with the authors, ChatGPT Astra 6.3 (OpenAI) developed much of the technical content, drafted the manuscript, wrote the Lean formalisation and assisted with several rounds of review and revision. Claude Opus 5.5 (Anthropic) refined the proofs and exposition, checked examples, compared the formal statements with those in the paper and extended the Lean proofs.

The manuscript has already undergone thorough review, and Lean has checked the proofs of the formalised results. Before submitting the paper for peer review, the authors will check all the arguments in detail and verify that the formal statements faithfully capture the mathematical claims made in the manuscript.

\clearpage
\appendix
\restatingtrue
\section*{Appendices}
Appendices~\ref{app:tree}--\ref{app:necessity} give details of the tree presentation, the cover test, prime symmetry and the converse translation. Appendix~\ref{app:extraction} gives the proofs omitted from Sections~\ref{sec:extraction}--\ref{sec:reading}. Appendix~\ref{app:sharp} treats the splitting test, examples and existential formulas. Appendices~\ref{app:pure} and~\ref{app:further} give further consequences, including the proof of Corollary~\ref{cor:korec}. Appendix~\ref{app:notation} collects the notation and the dependencies between the results. Appendix~\ref{app:lean} compares the proofs with their Lean formalisation. Results with deferred proofs are restated below.

\section{The tree presentation}\label{app:tree}
\rsTree*

A bottom-up automaton gives the empty tree a fixed state. At each node it computes a state from the label and the two child states, and it accepts according to the state at the root. It reads several trees on their \emph{convolution}, the union of their shapes with missing labels padded by blanks. A nondeterministic machine is made deterministic by storing the set of possible states, including at the empty tree.

\begin{proof}[Proof of Proposition~\ref{tree-prop}]
\emph{Arranging the primes.}
Let $q\ge1$ be a common multiple of the periods and ratio coefficients in the descriptions and of all positive integers below the largest unary threshold, taken to be $1$ in the absence of unary tests. Take $q=1$ for an empty list of constraints. Arrange the primes in columns $0,\ldots,q$ as follows.
\begin{itemize}
\item Row $0$ contains each prime divisor $p$ of $q$ in column $p$.
\item For $n\ge1$, in each column $i<q$ with $\gcd(i,q)=1$, put the $n$th prime congruent to $i$ modulo $q$ in row $n$.
\end{itemize}
The remaining positions are unused. For instance, with $q=4$ the first row has just $2$ in column $2$. Columns $1$ and $3$ then start with $(5,13,\ldots)$ and $(3,7,\ldots)$, respectively. Dirichlet's theorem ensures that the lists continue indefinitely. For $q=1$ all primes occur in column $0$ after the empty first row. Every prime occurs exactly once, and reducing its column number modulo $q$ gives its residue.

\emph{Encoding an integer.}
Replace each prime by its exponent and each unused position by zero. A node carries one bit per column. The leftmost path, following left children, carries the least significant bits of the successive rows, starting with row~$0$ at the root. Right edges lead to successively higher bits in the same row. Only nodes on the leftmost path may have left children. Missing bits are zero. Trim all redundant zeros by requiring every leaf to carry at least one $1$. In particular, the empty tree codes $1$. Unique factorisation gives a computable bijection between integers in $D$ and these trees. An automaton can check the leaf condition, the prohibition of left edges after a right edge, and the two rules for unused positions (row~$0$ and later rows).

\emph{Comparing products.}
One test $axy=bz$, with fixed divisors $a,b$ of $q$ and $y,z$ optionally set to $1$, covers equality, multiplication, ratios and singleton tests below the thresholds. On each row, read the bits from most to least significant. In each column start with $d=0$ and update $d\gets 2d+u+v-w$ on bits $u,v,w$ of the three exponents. At the prime $p$ this gives $d=\nu_p(x)+\nu_p(y)-\nu_p(z)$. A missing row has difference zero in every column. In particular the empty convolution represents $x=y=z=1$ and is accepted exactly when $a=b$. The required value is $\nu_p(b)-\nu_p(a)$ in row~$0$ and zero in every later row. The state stores the current row differences and a flag recording whether every row below has zero differences. Only the root must check the targets for row~$0$. Choose $B\ge2$ bounding the absolute target values. Once $|d|>B$, the next magnitude is at least $2|d|-2>B$, so one overflow state suffices.

\emph{Testing residues.}
Read each row in the same direction. Starting with $r=1\bmod q$, on a label with bits $u_i$ update
\[
                r\gets r^2\prod_{i:u_i=1}i\pmod q.
\]
Each exponent read so far doubles and gains its new bit. Thus $r$ is the product of the prime powers in that row modulo $q$. Multiply the row results along the leftmost path to obtain the integer modulo $q$. This decides every periodic tail. For each smaller input use the singleton tests to substitute the prescribed answer. Boolean operations now give all the relations, restricting inputs to valid codes throughout.
\end{proof}

\emph{Deciding sentences.}
Regular tree languages admit effective Boolean operations and projection \cite{BG}. Use the multiplication graph to evaluate terms via existential variables. For an existential quantifier require a valid witness code before projecting it away. The witness can extend below all visible trees. Where they are absent, start with the state of the empty tree and close under transitions with a witness label and two states already obtained. This finite computation gives exactly the states possible there, by induction on witness height. At visible nodes keep both the state for an absent witness subtree and the set of states possible with any witness subtree. An absent witness node forces both its children to be absent. At a negation complement relative to tuples of valid codes. This also works with several codes per element, using the given equality automaton. For a sentence, test acceptance of the empty convolution.

\section{Completeness of the cover test}\label{app:cover}
\rsCoverTest*
\begin{proof}
This proof uses \useref{Definition}{coverdef}: a cover of $E(\bar z,n)$ is a finite list of equations $bn=az_i$ with $a,b\in D$ and $0\le i<d$ such that every tuple of $E$ satisfies one of them. On a linear set write the coordinates as affine functions $f(\lambda)$ for $n$ and $g_i(\lambda)$ for $z_i$, $\lambda\in\N^h$, $g_0=1$. If $h=0$ the set is a singleton, so take its constant last coordinate. For $h>0$ a nonzero affine function vanishes at no more than $(N+1)^{h-1}$ points of $\{0,\ldots,N\}^h$. So if $k$ equations $bf=ag_i$ cover the box for $N\ge k$, one of them holds identically, and $f$ is proportional to $g_i$, or constant if $i=0$. The ratio is positive since the base is. Conversely one identity per linear set gives a cover.
\end{proof}

Suppose $R\in\CC_d$. In a $\CC_d$-description of $R$ each comparison between $n$ and an earlier coordinate holds for at most one $n$ when $\bar z$ is fixed. The unary predicates on $n$ may have a common period $P'$ different from the period $P$ computed from the input formula. To evaluate $\evr Rr$, put $P''=\lcm(P,P')$ and use the numbers congruent to $r$ modulo $P''$. Along this class replace all unary tests of $n$ by their eventual answers and all comparisons between $n$ and earlier coordinates by false. This gives a $\CC_{d-1}$-description of $\evr Rr$, because the relation has the same eventual answer on the entire class $r\bmod P$. Consequently $\ev R,E\in\CC_d$, and $E$ has a cover by Lemma~\ref{cover}.

For \emph{any} computed cover, substituting $n=az_i/b$ in a description of $E$ is legitimate once we impose $b\mid az_i$. For $i>0$ this is the unary test $(b/\gcd(a,b))\mid z_i$. A comparison involving $n$ becomes a ratio test after clearing denominators, or an equality to a constant. For a unary predicate $U(n)$ with eventual period $P_U$, the guarded set $\{t\in D:b\mid at,\ at/b\in U\}$ is ultimately periodic, since replacing $t$ by $t+bP_U$ preserves integrality and raises an integral argument by $aP_U$. When $i=0$ the substitution evaluates a constant or fails the integrality test. Hence every restriction belongs to $\CC_{d-1}$, and all recursive calls accept by induction on $d$.

\subparagraph*{Recognising a failed test.}
Each cover equation gives at most one last coordinate for fixed earlier ones, so a cover bounds the exceptional fibres. Thus $2x<3y$ (with $y$ last) and strict betweenness $x<z<y$ fail because their exceptional fibres are finite but unbounded. For $x+y=2z$ the fibres have at most one point, but on the linear set $(2+2i,2+2j,2+i+j)$ the last coordinate is proportional to no earlier one, so the box argument of Proposition~\ref{covertest} rules out a cover. The test therefore uses the locations of exceptions, not only their number.

\section{Proof of prime symmetry}\label{app:symm}
\rsColour*
\begin{proof}
This proof uses \useref{Definition}{colourdef}. As $\hat\pi$ is an automorphism of $(D,\times)$, it suffices to check unary and ratio tests. We have $\hat\pi(x)\equiv x\bmod Q$, and $\hat\pi^{\pm1}$ fixes every number with only special prime factors, in particular exceptions and coefficients. If $x$ is an exception, $\hat\pi(x)=x$. Otherwise $\hat\pi(x)$ is no exception either, for else $x=\hat\pi^{-1}(\hat\pi(x))=\hat\pi(x)$, and membership of both is decided by their common residue modulo a divisor of $Q$. Ratio tests are preserved since $\hat\pi$ is injective, multiplicative and fixes $a,b$.
\end{proof}

\rsSymm*
\begin{proof}
This proof uses \useref{Lemma}{lem:colour}, the notation of Section~\ref{sec:membership} with the reconstruction \eqref{reconstruct} (p.~\pageref{reconstruct}), and \useref{Definition}{coverdef}, by which a cover of $E(\bar z,n)$ is a finite list of equations $bn=az_i$ with $a,b\in D$ and $0\le i<d$ such that every tuple of $E$ satisfies one of them.

For a relation in $\CC$, use the colouring of a $\CC$-description with a separate label for each special prime (Lemma~\ref{lem:colour}).

Conversely, induct on arity, the case of sentences being immediate. Form $P,\evr Rr,\ev R,E$ as in Section~\ref{sec:membership}. Refine the given colouring by residues modulo $P$, and give individual labels to the primes dividing $P$ and to all primes in finite refined classes. Call these finitely many primes $S_0$. Every permitted permutation preserves residues modulo $P$ and bijects each class $r$ with itself, sending the fibre at $\bar z$ to the fibre at the image of $\bar z$. Since ``the fibre contains almost all of the class'' is invariant under bijections, each $\evr Rr$, hence $\ev R$ and $E$, is invariant.

If $(\bar z,n)\in E$, every prime outside $S_0$ dividing $n$ divides some $z_i$. Otherwise exchange it with arbitrarily many primes of its class outside the support of the tuple, which gives infinitely many last coordinates for the same $\bar z$. Compare \cite[item 4(b).6]{KorecList}, \cite[Lemma 2.4]{Stone} and \cite[Fact 3.8 and Lemma 3.10]{EZ}.

Take a linear set of $E$ with base $(\bar c,b)$. We claim that the equations $n=b$ and $c_i n=bz_i$ for $1\le i<d$ cover it. Otherwise take a point $(\bar c+\bar a,b+h)$ missing all of them. Then $h>0$ and $hc_i-ba_i\ne0$ for each $i$. The displacement is a nonnegative integer combination of generators, so
\[
       (\bar c+k\bar a,b+kh)\in E\qquad(k\in\N).
\]
Choose a prime $p\notin S_0$ dividing neither $h$ nor any $hc_i-ba_i$, and take $k\ge0$ with $b+kh\equiv0\bmod p$. Then $h(c_i+ka_i)\equiv hc_i-ba_i\not\equiv0\bmod p$ for every $i$. This contradicts the preceding paragraph.

The lists for all linear sets together cover $E$. For each restriction, fix also the primes dividing the coefficients of its covering equation. This makes the restriction invariant. By induction all restrictions and all $\evr Rr$ belong to $\CC$, so \eqref{reconstruct} gives $R\in\CC$.
\end{proof}

One can also deduce the converse from Theorem~\ref{dich}(v), since permuting the primes of an infinite colour class gives infinitely many automorphisms. The proof above avoids the construction of arithmetic.

\section{Proof of the necessity lemma}\label{app:necessity}
\rsNecessity*

\begin{proof}
Apply \useref{Theorem}{symm} to the colouring that gives each prime of $S$ its own colour and colours every other prime by its residue modulo $Q$. This gives a $\CC$-description $\delta$ of $R$. Choose $L\ge1$ at least as large as all primes in $S$ and all coefficients, thresholds and periods in $\delta$, with $Q\mid L!$, and put
\[
 W=L!,\qquad w=\prod_{p\in S}p^{\nu_p(W)}.
\]
Thus $W$ is a multiple of every period of $\delta$, and $w$ keeps exactly the powers of the primes of $S$ in $W$. We prove that $w$ works. By \useref{Lemma}{proflemma}, $W$ then works too. The algorithm of Section~\ref{sec:reverse} needs neither number.

\emph{Removing small primes outside $S$.}
Let $\bar x\sim_w^Q\bar y$ (\useref{Definition}{profdef}). For each prime $p\le L$ outside $S$ that occurs in either tuple, exchange $p$ with a prime above $L$ in the same residue class modulo $Q$, choosing distinct new primes that occur in neither tuple. Dirichlet's theorem supplies them, since $p$ is coprime to $Q$ (compare \cite[Lemma 2.8]{Stone}). These exchanges preserve $R$ by hypothesis and the profile at $w$ by Lemma~\ref{proflemma}. We keep writing $\bar x,\bar y$ for the new tuples.

Now every entry at most $L$ divides $w$, since it divides $W$ and has only prime factors in $S$. So if $x_i\le L$ or $y_i\le L$, the singleton tests give $x_i=y_i$. All ratio tests $ax_i=bx_j$ with $a,b\le L$ also agree. Indeed, suppose such a test holds on one tuple and cancel $\gcd(a,b)$. The reduced coefficients are coprime, so each divides the entry on the opposite side. They are at most $L$ and have no prime factor outside $S$, so both divide $w$, and the reduced test belongs to the profile.

\emph{Which coordinates move together?}
Group the indices by the value of $y_i/x_i$, for the two tuples just obtained. If $ax_i=bx_j$ with $a,b\le L$, then $ay_i=by_j$, so $i$ and $j$ lie in the same group. We leave the group with quotient $1$ fixed. In every other group all entries of both tuples exceed $L$.

\emph{One multiplier for a whole group.}
For each group $\Gamma$ with quotient different from $1$ we claim that there are arbitrarily large primes $b$ with
\begin{equation}\label{bchoice}
 b\equiv1\pmod Q,\qquad b x_j\equiv y_j\pmod W\quad(j\in\Gamma).
\end{equation}
Fix a prime $p\mid W$ and put $e=\nu_p(W)$. For $0\le k\le e$ the entries $x_i$ and $y_i$ agree on divisibility by $p^k$: for $p\in S$ by the quotient tests, as $p^k\mid w$, and for $p\notin S$ because $p\le L$ divides neither entry.

If $p^e$ divides every $x_j$ with $j\in\Gamma$, it divides every such $y_j$, and the residue $1$ serves modulo $p^e$. Otherwise choose \emph{any} $i\in\Gamma$ with $p^e\nmid x_i$ and write
\[
 x_i=p^h u,\qquad y_i=p^h v,\qquad h=\nu_p(x_i)=\nu_p(y_i)<e.
\]
Then $u$ and $v$ are units modulo $p^e$. As $p^h\mid w$ (with $h=0$ for $p\notin S$), the quotient tests give $u\equiv v\bmod Q$. Take $c\equiv vu^{-1}\bmod p^e$. Since $u$ is also invertible modulo $\gcd(Q,p^e)$, we get $c\equiv1$ modulo this divisor of $Q$. For every $j\in\Gamma$, cancelling $p^h$ in $x_iy_j=y_ix_j$ gives
\[
 u y_j=v x_j,\qquad\text{hence}\qquad c x_j\equiv y_j\pmod{p^e}.
\]
Only $u$ is inverted, so $h$ need not be the least exponent of $p$ in the group.

The Chinese remainder theorem combines these residues into a unit modulo $W$ congruent to $1$ modulo $Q$, since $Q\mid W$, and Dirichlet's theorem gives \eqref{bchoice}. If $W=1$ there are no constraints.

\emph{Preserving membership.}
Process the groups with quotient different from $1$ one at a time, and let $\bar z$ be the current tuple, initially $\bar x$. Choose $b$ as in \eqref{bchoice} and a different prime $b'\equiv1\bmod W$, both larger than $L$ times every current entry. Multiplying the group by either prime preserves every ratio test with coefficients at most $L$. Within the group the factor cancels. Across its boundary no such test held, and none can start to hold, because a scaled entry alone exceeds the other side. The same holds at every later step.

First multiply the group by $b'$. Its entries stay above $L$ and keep their residues modulo every period of $\delta$, so $\delta$ gives the same answer. Then exchange $b'$ and $b$. Both primes lie outside $S$ and are $\equiv1\bmod Q$, so this preserves $R$. Neither divided a current entry before the multiplication, so the net effect is to multiply the group by $b$. By \eqref{bchoice} its entries now agree with $\bar y$ modulo $W$, and earlier groups are untouched.

At the end every unary and ratio test of $\delta$ has the same value on the current tuple as on $\bar y$. Every step preserved membership in $R$, so $R(\bar x)\leftrightarrow R(\bar y)$.
\end{proof}

\begin{example}\label{ex:necessity}
Let $\varphi$ say that $x_2=2x_1$ and $x_1$ is odd, so $Q=2$ and $S=\{2\}$, and suppose that $\delta$ expresses oddness by the residues $1$ and $3$ modulo $4$. We may take $L=4$, $W=24$ and $w=8$. The pairs $(3,6)$ and $(7,14)$ have the same profile at $8$ but not at $24$, which tests divisibility by $3$. Exchanging $3$ and $5$ gives $(5,10)$, and the two coordinates form one group, with quotient $7/5$.

Modulo $8$ we may use the \emph{second} coordinate, although $10$ has a larger exponent of $2$ than $5$. With $u=5$ and $v=7$ we need $5b\equiv7\bmod8$, that is, $b\equiv3\bmod8$, which corrects both coordinates. Modulo $3$ we need $b\equiv2$, so $b\equiv11\bmod24$. Multiplying by $73\equiv1\bmod24$ gives $(365,730)$, and exchanging $73$ with $59\equiv11\bmod24$ gives $(295,590)$, which agrees with $(7,14)$ modulo $24$ and still satisfies $x_2=2x_1$.
\end{example}

\section{Omitted proofs for the construction of arithmetic}\label{app:extraction}
\rsChange*
\begin{proof}
Recall from \useref{Lemma}{inftest} that $\Inf_w\psi(w)$, that is, $\forall b\,\exists w\,(\psi(w)\land w\nmid b)$, holds exactly when $\psi$ has infinitely many solutions. When $P$ is a fibre period and $\varphi(P)\mid e$, we have $nw^e\equiv n\bmod P$ for every eligible $w$ by Euler's theorem. There are infinitely many eligible $w$, and all sufficiently large ones give the eventual answer.

In general, take an actual fibre period $P'$ of $F$. Each residue $s\bmod P'$ attained by an eligible $w$ is attained infinitely often, since adding multiples of $PP'$ to $w$ preserves eligibility and the residue. On these $w$, for fixed $\bar z$ and $n$, the answer eventually equals the eventual answer of $F(\bar z,\cdot)$ on the class of $ns^e$ modulo $P'$. So the test is the disjunction of these answers over the attained residues $s$, and splitting on $n\bmod P'$ makes it a Presburger formula.
\end{proof}

\rsReduce*
\begin{proof}
This proof uses Algorithm~\ref{alg:cover} (p.~\pageref{alg:cover}) with \useref{Theorem}{thm:covertest}, the reconstruction \eqref{reconstruct} (p.~\pageref{reconstruct}) and \useref{Lemma}{change}. Follow a rejecting branch of Algorithm~\ref{alg:cover}, computing each exceptional part by \eqref{tail-formula} and symmetric difference. Each recursive call either evaluates \eqref{tail-formula} at a residue representative or takes a restriction as in \eqref{reconstruct}. Use the positive representative $P$ for residue zero modulo $P$. The modulus, representatives and coefficients are auxiliary variables. At each node the exponent is fixed as $P!$ for the intended period at that node, even for wrong guesses. Since arity decreases and unary relations pass the test, line~4 eventually rejects a relation $E(\bar z,x,y)$ with finite fibres in $y$ and no cover.

If $\bar z$ is empty we are done. Otherwise compute the change equations $dy=ax+b(\bar z)$ of Section~\ref{sec:extraction}, and call a point of $E$ \emph{marked} if it lies on one of the ratios $dy=ax$ with $a>0$ from this list. We claim that if the section of $E$ at a fixed $\bar z$ has a cover, then its unmarked points have bounded $y$.

Indeed, above the constants of such a cover, each unmarked point satisfies $y=rx$ for some positive ratio $r$ of the cover. If $(x,y+q)$ also lies in the section, then $rx+q=r'x$ for another ratio $r'$ of the cover. Otherwise $(dr-a)x=b(\bar z)$ for a change equation, with $dr\ne a$ since the point is unmarked. In either case each choice from the finite lists determines at most one $x$ and hence at most one $y$.

Test by Presburger elimination whether some $\bar z$ leaves unbounded $y$ among unmarked points. If so, find such a tuple by enumeration and take the original section there, which by the claim has no cover. Otherwise delete the marked points and project away $x$. The resulting fibres are finite. A cover of the projection together with the deleted ratios would cover $E$, so we can repeat with one fewer coordinate. The fixed coordinates and ratio coefficients are auxiliary variables. At any fixed guesses the operations preserve Presburger definability by Lemma~\ref{change} and closure under sections, Boolean operations and projection.
\end{proof}

\rsChanges*
\begin{proof}
Take a common multiple $q$ of the congruence moduli after quantifier elimination. As for the change equations of Section~\ref{sec:extraction}, with either coordinate in the role of $y$, the points $(t,z)$ at which replacing $t$ by $t+q$ changes the answer lie on finitely many equations $dt=az+c$ with $d>0$. Those with $a=0$ fix a single $t$, and each other equation gives at most one $z$ per $t$. So for large $t$, $|E_t\triangle E_{t+q}|$ is at most the number $k$ of equations with $a\ne0$. Likewise the changes of rows lie on finitely many equations $dz=at+c$ with $d>0$. Let $B\ge1$ be at least their number. Each equation gives at most one change per row and, if $a\ne0$, at most one row per position $z$. Choosing $A$ above the values $c/d$ of the equations with $a=0$ proves the lemma.
\end{proof}

\rsThin*
\begin{proof}
Apply \useref{Lemma}{changes} to the relation of \useref{Proposition}{reduce} at $\auxint$. Put $K=k+1$. We claim that if $|E_t|>A+KB$, at most $\beta=BK(K+1)$ rows differ from $E_t$ in at most $k$ positions.

Call a block $s,s+q,\ldots,s+(K-1)q$ \emph{full} if it lies in $E_t$. Some full block starts at an $s\ge A$. Otherwise every occupied position at or above $A$ is at most $K-1$ steps before a change, and the at most $B$ changes of the row account for at most $KB$ such positions. As $E_t$ is finite, take the largest such start $s$. Consider $K+1$ successive disjoint blocks of length $K$ in this progression, starting at $s$. The first is full and each of the next $K$ contains a hole by maximality. A row differing in at most $k$ positions cannot be empty throughout these blocks, since it would miss $K$ points. Nor can it be full throughout, since it would fill $K$ holes. It therefore changes somewhere among these $K(K+1)$ positions, all at or above $A$. At most $B$ rows change at each, proving the claim.

Test by Presburger elimination whether arbitrarily large $t$ satisfy $|E_t|>A+KB$. If so, use $\Prov(t,y)\Leftrightarrow |E_t\triangle E_y|\le k$ with the bound just proved. Infinitely many pairs $(t,t+q)$ survive by Lemma~\ref{changes}, and each covering equation accounts for at most one. Otherwise only finitely many finite rows exceed the threshold. Find a uniform bound $\beta\ge1$ by testing successive integers and take $\Prov=E$, so all of $E$ survives.

In either construction $L$ keeps a provisional row only if it has at most $\beta$ elements. This test is essential even for the intended guess in the comparison case. If $E_t=\{1,\ldots,t\}$ for even $t$ and $E_t=\varnothing$ otherwise, every two odd inputs pass the comparison. Both size tests forbid a fixed number of distinct witnesses, so they are first-order and preserve Presburger definability at every fixed guess.
\end{proof}

For a second example take $E(t,z)\Leftrightarrow 2z\le t\land z\equiv t\pmod2$. With $q=2$, increasing $t$ by $2$ adds at most one point, so $k=1$ works. A row changes at $z$ exactly when $2z\le t<2z+4$ and $t\equiv z\pmod2$. This gives at most two changes per row and two rows per position. Thus $A=1$, $B=2$ and $\beta=12$ suffice.

\rsAffFamily*
\begin{proof}
This proof uses the form \eqref{linesformula} (p.~\pageref{linesformula}) and \useref{Definition}{coverdef}, by which a cover of a binary relation is a finite list of lines $y=c$ and $by=at$ containing all its points. Every nonzero generator $(a,b)$ in a semilinear decomposition has $a>0$, since a vertical generator would give an infinite fibre. If two generators in one linear set had different slopes, adding $ia_2(a_1,b_1)+(m-i)a_1(a_2,b_2)$ to the base for $0\le i\le m$ would give $m+1$ outputs at one input, for arbitrary $m$. Thus each infinite linear set lies on a line of nonnegative rational slope, and its projection to the input is ultimately periodic. Taking a common period and threshold gives \eqref{linesformula} effectively. If every active line were horizontal or passed through the origin, these lines together with the finitely many earlier points would form a cover.
\end{proof}

\rsGoodRatio*
\begin{proof}
This proof uses \useref{Theorem}{extraction-thm} and \useref{Lemma}{orbit}. Since $p\nmid M$, every $d_j$ of an active line is a unit modulo $p^n$, so the modulus $\QL p^n$ determines $\Hit(p^n,\cdot)$ beyond $\TL$, and we use it in Lemma~\ref{orbit}. Horizontal lines give no hits, since $p\nmid B_j$ for them. By the Chinese remainder theorem the hit residues are
\[
 \Hits_{p^n}=\{(r,-B_j/A_j\bmod p^n):r\in\Z/\QL\Z,\ j\in J_r,\ A_j>0\}
       \ \subseteq\ \Z/\QL\Z\times\Z/p^n\Z .
\]
A line through the origin contributes a zero second coordinate, and the line with $A_iB_i\ne0$ from Theorem~\ref{extraction-thm} a unit second coordinate.

Reduction from level $n+1$ to level $n$ maps $\Hits_{p^{n+1}}$ onto $\Hits_{p^n}$. The sizes are nondecreasing and bounded by $\sum_r|J_r|$, so reduction is eventually bijective on these sets. Reduction also maps $\Stab_{p^{n+1}}$ into $\Stab_{p^n}$, and once each hit has a unique lift among the hits, this group homomorphism is injective. Indeed, a unit reducing to the identity must then fix each hit in $\Hits_{p^{n+1}}$. Its first component is unchanged by reduction, hence $1$, and its second component fixes a unit, hence is $1$ as well.

So the orders of the stabilisers are eventually nonincreasing positive integers, hence eventually constant. The order of $U_{\QL}\times U_{p^n}$ grows by the factor $p$ at every step, and so does the index once the orders of the stabilisers are constant.
\end{proof}

\rsCoprime*
\begin{proof}
This proof uses $\Val_M$ from \useref{Proposition}{valprop}. Replace each ambient argument $x$ by an internal $X$ with $\Val_M(x,X)$ and evaluate the arithmetical formula internally. For one integer $x_0$ coprime to $M$ use the internal numeral $x_0$. Conversely, substitute the Presburger definition of $R$.
\end{proof}

\section{Details on the least step and the examples}\label{app:sharp}
\subparagraph*{Details for Lemma~\ref{lem:gaps}.}
\emph{Bounded gaps.} Let $g_0\ge0$ bound all these gaps, and sort the exponents of a tuple together with an extra zero. Across any adjacent gap greater than $g_0+h$, subtract $h$ from every exponent above it. For the set $I$ of coordinates above the gap the new gap still exceeds $g_0$, so the smaller tuple lies outside $F_I$ whatever the cofactors, and the section is unchanged. Repetition leaves all exponents at most $d(g_0+h)$, so there are finitely many sections.

\emph{Fixed low entries.} Fix the low entries and put $x_i=c_i p^n$ on $I$, with $c_i$ fixed. For $n\ge P$ the choice of $h$ ensures that scaling preserves every coordinate modulo $P$, so all congruence tests agree. Each linear inequality tests the sign of an expression $Cp^n+C'$ with fixed $C,C'$, and $Cp^n+C'$ and $Cp^{n+h}+C'$ eventually have the same sign. So these tuples eventually leave $F_I$.

\emph{The automaton.} Read positive integers in parallel in base $p$, least significant digit first, allowing padding by zeros at the most significant end. To test an inequality $b+\sum_i a_i x_i\ge0$, start with carry $c=b$. On digits $d_i$ update
\[
 c\ \longleftarrow\ \left\lfloor\frac{c+\sum_i a_i d_i}{p}\right\rfloor.
\]
Induction on the number $\ell$ of columns read shows that $c$ is the floor of the affine form on the low $\ell$ digits divided by $p^\ell$, also for negative coefficients. The absolute carry stays at most $|b|+\sum_i|a_i|+1$. Test $c\ge0$ at the end. For congruences track the current residues and place values. Combine the tests by a product of automata, checking also that each coordinate has a nonzero digit.

\emph{The search.} Let the automaton for $F_I$ have $n_I$ states. We test for a gap greater than $n_I+1$. Equivalently, we seek an accepted word in three blocks. The first is nonempty and contains a nonzero digit in every low coordinate. The second has length $n_I+1$. All high digits in both blocks are zero, and every high coordinate has a nonzero digit in the third block. Indeed, on a word with such a gap we can end the first block just after the last low coordinate has appeared, or after the first column if $J=\varnothing$. Conversely, if the first block has length $b$, the low valuations are at most $b-1$ and the high valuations at least $b+n_I+1$.

It suffices to try first and third blocks of length at most $n_I2^d$, where $d$ is the arity. In each block track the automaton state and the set of coordinates in which a nonzero digit has appeared in that block. Keep the first letter of the first block. Deleting loops in the remaining run in that block and in the run in the third block preserves all the tests. Each shortened run has fewer than $n_I2^d$ transitions.

In the middle block a state of the original automaton repeats. Write the whole word as $UVW$ with $V$ the nonempty segment between these two occurrences. The words $UV^kW$ remain accepted for every $k\ge0$. All high digits throughout $UV$ are zero and every low coordinate has a nonzero digit in $U$, giving \eqref{eq:loop}. The gaps are therefore unbounded. The fixed-entry argument rules out $J=\varnothing$.

\emph{Infinitely many sections.} In \eqref{eq:loop} the low entries may vary, but their exponents are fixed. Suppose there were only finitely many sections, and choose one cofactor tuple distinguishing each pair of distinct sections. For every $k$ the exponent tuples of $\bar x(k)$ before and after scaling have different sections, as the cofactors of $\bar x(k)$ witness, so one of the chosen tuples distinguishes them. On each chosen tuple, however, the low entries are fixed and the high ones are fixed multiples of $p^{sk}$, so the fixed-entry argument gives eventual agreement on the entire finite list, a contradiction.

\subparagraph*{Keeping the low entries readable by $\Val_M$.}
In Section~\ref{sec:minima} we want the low entries of \eqref{eq:loop} to keep their initial valuations at all primes dividing $M$, which at $p$ itself holds by \eqref{eq:loop}. For each other prime $q\mid M$, work modulo a power of $q$ larger than all $x_j(0)$ with $j\in J$. Prepending $V$ to a suffix acts on its value in coordinate $j$ by $z\mapsto [V]_j+p^sz$, where $[V]_j$ is the value of the digits of $V$ in that coordinate, and this map permutes the residues since $q\ne p$. Let $\tau$ be a common multiple of the orders of these permutations ($\tau=1$ if there are none). At $k=\tau n$ the suffixes are congruent to those at $k=0$, and restoring the prefix $U$ preserves the congruence, so the valuations agree. This justifies replacing $V$ by $V^\tau$.

\subparagraph*{Starting from any one progression.}
Even without the construction of Proposition~\ref{valprop}, the specified coding on $1+M\N$ suffices for Section~\ref{sec:least-step}. Use that copy for internal arithmetic and put $e=M!$, a multiple of $\varphi(M)$. Then
\[
 \Val_M(x,X)\quad\Longleftrightarrow\quad
 \exists T\,\big(x^e=[T]_M\land X^e=1+MT\big).
\]
The first equality compares the ambient power with the representative of $T$ and forces $x$ to be coprime to $M$. The second is internal. Conversely, for $x$ coprime to $M$, Euler's theorem gives $x^e\equiv1\bmod M$, which supplies $T$. The two powers agree numerically, so $X=x$. The fixed exponent is written by repeated multiplication, and the numeral $M$ is used only internally.

\subparagraph*{Finding the exponent by a search.}\label{app:search-exp}
Section~\ref{sec:minima} also gives a way to find the test without computing the affine pieces. For a nonsplitting $p\mid M$, enumerate $I,h$, positive coefficients $c_i,a_j$, positive integers $\lambda,P_\mu$, an index $n\ge0$ and a rational affine function $g$ of positive slope. With $p'=p$ and $X=p^{\lambda n}$, check
\[
  p^\lambda X\equiv X\pmod{P_\mu},\qquad
  \forall x\ge X\quad (x\equiv X\pmod{P_\mu}\ \longrightarrow\ \mu(x)=g(x)).
\]
The second test includes the existence of the minimum $\mu(x)$. It is Presburger after clearing denominators, since all the data are fixed. By the choice of $\lambda$ in Section~\ref{sec:minima}, some choice succeeds. The first test keeps $p^{\lambda j}$ in the residue class of $X$ for every $j\ge n$, so the second gives completeness of \eqref{eq:diff} with $v_0=p^{n+1}$. Only $I,h,\lambda$ enter the formula. The remaining data certify that the intended choice succeeds.

\subparagraph*{Why the quantifiers in \eqref{eq:diff} matter.}
To test the formula itself we may start with $M=1$. Take $p'=w=2$ and $h=\lambda=1$, and use the first coordinate as the high one. Consider
\[
 R(x,y,z)\quad\Longleftrightarrow\quad z=\max(x+y,2x).
\]
Here $R(1,1,z)$ defines $2$, then $R(x,y,2x)$ tests $x\ge y$, and taking the smaller addend first gives addition. In the tuple $(v,au,z)$ the two possible outputs before and after doubling $v$ are strictly ordered. The smaller is $\max(v+au,2v)$, which dominates $u$ and is minimised at $u=1$, so the least common bound on $u,z$ is $\mu_a(v)=\max(v+a,2v)$. Choosing $a=2v$ separately at each tested $v$ would give
\[
 (\mu_a(v),\mu_a(2v),\mu_a(4v))=(3v,4v,8v),
\]
so the differences would incorrectly give $Z=4$, whereas every fixed $a$ gives the correct ratio $2$ for $v\ge a$.

Minimality matters even for $R(x,y)$ given by $x\le y$. Disagreement occurs for $v\le y<2v$, so the least bound is $v$, but allowing arbitrary feasible bounds would let us use $v^2$ throughout, again giving the false ratio $4$. 
To see why the recurrence alone does not suffice, take $R(x,y)$ given by $x\equiv1\bmod3$ or $y=x+1$. Conjoin $\exists z\,\neg R(x,z)$ to delete the full rows. This gives $L$ with $\QL=3$ and $(A,B,d)=(1,1,1)$ on classes $0$ and $2$, hence $M=3$ by Section~\ref{sec:counting}. Take $I=\{1\}$ and set $c_1,a_2,h,\lambda$ to $1$. For $p'=3$ and $x=3^n$ with $n\ge1$, the disagreements occur at $y=x+1,3x+1$, giving $\mu(x)=x+1$. For the guess $p'=w=v_0=2$, exactly one of $v,2v$ is $1$ modulo $3$ for every tested $v$. Thus $y=1$ always witnesses disagreement. All three minima are $1$, so omitting strict growth would admit every $Z>1$.

\rsEdge*
\begin{proof}
This proof uses \useref{Theorem}{thm:optimal-step}, \useref{Proposition}{valprop} and \useref{Lemma}{lem:finfib}. Each vertex has at most one neighbour, and $R_{\leftrightarrow}$ splits at $7$. For $p\ne7$ the Chinese remainder theorem gives $x=7n+2$ with arbitrarily large $\nu_p(x)$, and once $\nu_p(x)>\nu_p(3)$ we have $\nu_p(x+3)=\nu_p(3)$, so Lemma~\ref{lem:finfib} excludes splitting at $p$. Hence $7$ is the only splitting prime, and Theorem~\ref{thm:optimal-step} applies with $\Delta=7$. Now $7$ is the unique prime outside the domain of $\Val_\Delta$, and each $7^k u$ with $7\nmid u$ is a fixed product of definable integers.
\end{proof}

\rsParallel*
\begin{proof}
This proof uses \useref{Theorem}{thm:optimal-step} and \useref{Lemma}{lem:finfib}. Fix $p$, and exchange the coordinates and negate $c$ if necessary, so that $p\nmid b$. By the Chinese remainder theorem choose arbitrarily large $x$ with $p^n\mid x$ and $ax\equiv c\bmod b$. For large enough $x$ we have $y=(ax-c)/b>0$ and $(x,y)\in R$. Once $n>\nu_p(|c|)$, we have $\nu_p(y)=\nu_p(|c|)$ while $\nu_p(x)$ is unbounded, so Lemma~\ref{lem:finfib} excludes splitting at $p$. Thus $R$ splits at no prime, and Theorem~\ref{thm:optimal-step} gives ordinary addition.
\end{proof}

\rsAttained*
\begin{proof}
This proof uses \useref{Lemma}{lem:finfib} and Section~\ref{sec:least-step}. For every $p\mid b$, both coordinates are prime to $p$, so $R_b$ splits at $p$. For $p\nmid b$ choose $x\equiv1\bmod b$ with arbitrarily large $\nu_p(x)$. Then $p\nmid x+b$, so Lemma~\ref{lem:finfib} excludes splitting. Thus $\Delta=b$. Every automorphism fixes the primes outside $b$ by Section~\ref{sec:least-step}, and any permutation of its prime divisors preserves the relation, since both entries are coprime to $b$.
\end{proof}

\subparagraph*{Korec's argument on $D$.}
For $f(x)=ax+h$ with $a,h\ge1$, the test $x\mid f(x)$ is equivalent to $x\mid h$, so $h$ is the unique $u$ with $u\mid f(u)\land\forall x\,(x\mid f(x)\to x\mid u)$, using \cite[item 4(b).1]{KorecList} in place of $f(0)$. Then $hy=f(hx)$ defines $g(x)=ax+1$, and for positive $x,y,z$, $x+y=z\Leftrightarrow g(xz)g(yz)=g(z^2g(xy))$, the difference of the two sides being $az(x+y-z)$ \cite[item 2.15]{KorecList}.

\subparagraph*{Two existential theories.}
With the successor graph, $1$ is the unique solution of $u^2=u$ and the displayed identity for $a=1$ defines addition existentially. One can therefore express solvability of a Diophantine equation by existentially quantifying intermediate values of sums and products. Move negative terms to the other side and shift nonnegative unknowns to positive ones. This gives undecidability by \cite{Mati}.

For $R(x,y)$ given by $x<y$, the exceptional fibre at $x$ consists of $1,\ldots,x$, so $R\notin\CC$. For the decidability result of Krynicki and Zdanowski \cite[Theorem~5.7]{KZ05}, here is a short argument. Every satisfiable existential sentence in $(D,\times,<)$ has witnesses that are powers of $2$, including $2^0$. Take logarithms of any witnesses. Each atomic comparison becomes a comparison of homogeneous integer linear forms on nonnegative reals. Preserve the sign of every difference, including zero, and keep zero coordinates zero. The equalities define a subspace with a rational basis, so a rational point satisfies the same strict signs and keeps the positive coordinates positive. Clear denominators, obtaining nonnegative integers $n_i$. Then $2^{n_i}$ have the original truth values on all atoms, including those under negation. On these witnesses multiplication and order translate to addition and order on exponents, giving an existential Presburger decision procedure. This argument allows the constant $1$ but assumes no named integer greater than $1$.

\section{Pure multiplication and named constants}\label{app:pure}
\begin{corollary}\label{purecommon}
The relations common to addition and pure multiplication with arbitrary finite parameters are the Boolean combinations of $c\mid x_i$, $x_i=c$ and $ax_i=bx_j$ with $a,b,c\in D$ fixed. Without parameters they are the Boolean combinations of $x_i=1$ and $x_i=x_j$.
\end{corollary}
\begin{proof}
Let $R$ be definable in both languages. A formula of $(D,\times)$ with parameters is invariant under every permutation of the primes that fixes the prime divisors $S$ of its parameters. Lemma~\ref{necessity} with $Q=1$ gives a witness $w$ with $\supp(w)\subseteq S$. At $Q=1$ the quotient tests say $a\mid x_i$, so $R$ is a union of profile classes, that is, a Boolean combination of tests $a\mid x_i$, $x_i=a$ and $ax_i=bx_j$ with $a,b\mid w$. Without parameters $S=\varnothing$ forces $w=1$, which leaves only $x_i=1$ and $x_i=x_j$. Conversely the listed tests are definable in both languages, with the indicated parameters.
\end{proof}

For Presburger input without parameters, test whether tuples with the same pattern of equalities among $1,x_1,\ldots,x_d$ agree. With arbitrary parameters, run the cover test and impose at every recursive call the additional requirement
\begin{equation}\label{gcdtest}
\evr Rr=\evr Rs\quad\text{whenever}\quad\gcd(r,P)=\gcd(s,P),
\end{equation}
a finite set of Presburger equivalences. Then $\ev R$ is assembled from divisibility tests. For example, $x\equiv1\bmod3$ fails \eqref{gcdtest}, and $2x=y$ fails the pattern test without parameters, by $(2,4)$ and $(2,5)$.

\subparagraph*{Necessity of \eqref{gcdtest}.}
With a description as in Corollary~\ref{purecommon}, the eventual answer depends on $n$ only through $\gcd(n,\mu)$ for a common multiple $\mu$ of the divisors $c$ tested on $n$. Suppose $\gcd(r,P)=\gcd(s,P)$. For each prime $p\mid P\mu$ put $e=\nu_p(P)$ and $f=\nu_p(\mu)$. Choose lifts modulo $p^{\max(e,f)}$ of the two classes with the same gcd with $p^f$. If $e=0$ take $1$ for both. If $r\not\equiv0\bmod p^e$, arbitrary lifts work because the two valuations agree below $e$. Otherwise lift both to $0$. The Chinese remainder theorem now gives arbitrarily large $n_r,n_s$ in the two classes with $\gcd(n_r,\mu)=\gcd(n_s,\mu)$, so $\evr Rr=\evr Rs$. For $P=6$ and $\mu=12$, for instance, $2$ and $4$ lift to $8$ and $4$ modulo $12$. Restrictions preserve the form, since under $bn=az_i$ the test $c\mid n$ becomes $(bc/\gcd(bc,a))\mid z_i$ with guard $b\mid az_i$.

\subparagraph*{A prescribed tuple of constants.}
Fix $c_1,\ldots,c_k$ and let $S_{\bar c}$ be the primes dividing their product. An individual prime of $S_{\bar c}$ need not be definable, as fixing $6$ permits exchanging $2$ and $3$.

\emph{Step 1.} Run the cover test. If $R\notin\CC$ there is no such definition. Otherwise write its description as a formula of $\MM$ and decide \eqref{prof-test} with $Q=1$ and the extra condition $\supp(w)\subseteq S_{\bar c}$, which says that every prime divisor of $w$ is one of finitely many given primes. This is necessary by Lemma~\ref{necessity}, since a permutation fixing $S_{\bar c}$ pointwise fixes the constants. On success find such a $w$ and keep the profile classes meeting $R$, as in Section~\ref{sec:reverse}. Every divisor of $w$ is a product of primes of $S_{\bar c}$, so this gives a formula $\psi(\bar x;(p)_{p\in S_{\bar c}})$ of multiplication naming only these primes. For $c_1=6$, an unrestricted witness could name other primes: $x=5$ passes \eqref{prof-test} with $w=5$, although exchanging $5$ and $7$ fixes $6$.

\emph{Step 2.} With $e_{pi}=\nu_p(c_i)$, test whether $\psi$ is invariant under every permutation of $S_{\bar c}$ preserving the rows $(e_{p1},\ldots,e_{pk})$, by finitely many applications of Corollary~\ref{Mdecision}. Failure rules out definability. Otherwise quantify distinct primes $u_p$ with $c_i=\prod_pu_p^{e_{pi}}$ and require $\psi(\bar x;(u_p)_p)$. By unique factorisation the possible assignments are exactly the row-preserving permutations, and all give the same answer. For $c_1=6$, $x=2$ passes Step 1 and fails Step 2, and $x\in\{2,3\}$ passes both. Adding $c_2=4$ makes $2$ definable.

\rsKorec*
\begin{proof}
This proof uses \useref{Corollary}{purecommon}. Both structures define $0$ and $1$. In $(\N,+)$, $0$ is the identity and $1$ the unique nonzero element that is not a sum of two nonzero elements, and in $(\N,\times)$, $0$ is absorbing and $1$ is the identity. So the listed equations are definable in both. Conversely, fix which coordinates are zero. Splitting every quantifier into the cases zero and positive and simplifying with $0+x=x$ and $0x=0$ shows that the relation on the remaining coordinates is definable without parameters in $(D,+)$ and in $(D,\times)$, because sums and products of positive numbers are positive. By the parameter-free case of Corollary~\ref{purecommon}, the relation on the positive coordinates is a Boolean combination of equations $x_i=1$ and $x_i=x_j$. Taking the union over the finitely many zero patterns proves the claim.
\end{proof}

\subparagraph*{A direct argument.}
The parameter-free case of Corollary~\ref{purecommon}, and with it Corollary~\ref{cor:korec}, also follows from Theorem~\ref{symm} without Lemma~\ref{necessity}. Fix a $\CC$-description of $R$. As $R$ is definable in $(D,\times)$ without parameters, it is invariant under every permutation of the primes. Such a permutation can send the prime factors of a given tuple to distinct primes that exceed all thresholds and coefficients of the description and are congruent to $1$ modulo all its periods. Then every entry other than $1$ exceeds the thresholds and is congruent to $1$ modulo every period. A ratio test $ax_i=bx_j$ with coprime $a\ne b$ fails, since it would give $b\mid x_i$ and $a\mid x_j$, whereas every prime factor of an entry exceeds $a$ and $b$. So the description, and hence $R$, depends only on the pattern of equalities among $1,x_1,\ldots,x_d$.

\section{Further consequences}\label{app:further}
\rsTransfer*
\begin{proof}
This proof uses \useref{Theorem}{failure}. Substitute a definition of $R$ into the formulas of Theorem~\ref{failure}. An automorphism of $\mathfrak B$ fixing the parameters preserves $R$, so it fixes every prime not dividing $M$. For undecidability, treat the parameters as variables $\bar c$. Let $\psi(\bar c)$ say that the two defined ternary relations are graphs of binary operations on the defined domain, with identity elements $0$ and $1$, which satisfy the finitely many axioms of Robinson's arithmetic $\mathsf Q$ for the successor $x\mapsto x+1$. Read each sentence $\sigma$ of arithmetic in that structure as $\sigma^{\bar c}$. For the actual parameters $\psi$ holds, since the defined structure is a copy of $(\N,+,\times)$. Hence $\sigma\mapsto\forall\bar c\,(\psi(\bar c)\to\sigma^{\bar c})$ sends the sentences provable in $\mathsf Q$ into the theory of $\mathfrak B$ and those refutable in $\mathsf Q$ outside it, and these two sets are recursively inseparable \cite[Section~1]{ChengEI}. Only the finite reduct used by the definition is needed.
\end{proof}

\subparagraph*{The range of $n^2+1$.}
No prime $p\equiv3\bmod4$ divides an element of $X=\{n^2+1:n\in\N\}$, since $-1$ is not a square modulo such $p$. So every permutation of these primes induces an automorphism of $(D,\times,X)$. It fixes each element of $X$, and it maps no $y\notin X$ into $X$, for otherwise $y$ would equal its image, as the automorphism and its inverse fix every integer without prime factors $\equiv3\bmod4$. For any finite parameter set, pair up the infinitely many such primes dividing none of the parameters and exchange the primes in each pair. The resulting automorphism fixes the parameters and moves infinitely many primes. By Corollary~\ref{cor:transfer}, $(D,\times,X)$ defines no Presburger relation outside $\CC$, even with parameters, not even successor on one residue class. The same permutations extend to $\N$ by fixing zero. This rules out a definition of addition for this unary range predicate in Korec's question \cite[p.~35]{BesSurvey}. The argument concerns the range predicate only. Still, by \useref{Lemma}{inftest}, which expresses infinitude as $\forall b\,\exists u\,(\psi(u)\land u\nmid b)$, the sentence $\forall b\,\exists p\,(p\text{ prime}\land X(p)\land p\nmid b)$ says that infinitely many primes have the form $n^2+1$, so a decision procedure for the theory would settle this question.

\begin{corollary}\label{monotone}
For a total nondecreasing Presburger-definable $f:D\to D$, the theory of $(D,\times,f)$ is decidable exactly when $f$ is eventually constant or $f(n)=kn$ for a fixed $k\in D$ and all large $n$.
\end{corollary}
\begin{proof}
If the theory is decidable, Theorem~\ref{dich} puts the graph in $\CC_2$, and Lemma~\ref{cover} gives finitely many candidates $c$ or $qn$ for $f(n)$, each valid on an ultimately periodic set. On each class modulo a common period choose a candidate $a_rn+b_r$, with $a_r=0$ or $b_r=0$. Monotonicity gives $a_r\le a_{r+1}$ cyclically, hence a common slope. Slope $0$ forces eventual constancy, and otherwise the intercepts vanish and consecutive differences make the slope an integer. The converse is clear.
\end{proof}

The dichotomy extends to any finite list of Presburger relations. If all are in $\CC$, use common unary predicates, one tree presentation and a common refinement of the colourings. If one fails, its interpretation works in the larger language.

\begin{proposition}[Including zero]\label{zero}
Let $R_1,\ldots,R_k$ be Presburger relations on $\N$. A \emph{positive section} prescribes which coordinates are zero and lets the others range over $D$. The theory of $(\N,\times,R_1,\ldots,R_k)$ is decidable exactly when every positive section belongs to $\CC$. This is effective and equivalent to tree-automaticity and to infinitely many automorphisms. Otherwise the copy and the reductions of Theorem~\ref{failure} still exist.
\end{proposition}
\begin{proof}
Zero is the unique $z$ with $zx=z$ for all $x$, so $D$ and all positive sections are definable. If a section fails, restrict quantifiers to $D$. In particular the bound $b$ in the infinitude test $\forall b\,\exists u\,(\psi(u)\land u\nmid b)$ of \useref{Lemma}{inftest} ranges over $D$, as every positive integer divides $0$. If all pass, split variables into zero and positive cases. A product is zero exactly when a factor is, so atoms reduce to truth values, positive equalities and section tests, and a tree presentation needs one extra code for zero. If one fails, undecidability precludes a tree presentation. Automorphisms fix zero and correspond to automorphisms of the positive part preserving the sections.
\end{proof}

\subparagraph*{Powers of regular languages.}
For a regular language $L\subseteq\Sigma^*$ over a finite alphabet and
$H\subseteq\N$, let $\mathrm{pow}_H(L)=\{u^k:u\in L,\ k\in H\}$.
An exponent set $H$ is \emph{unary regular} if $\{a^k:k\in H\}$ is regular. Cachat \cite[p.~153]{Cachat} asked whether one can decide regularity of $\mathrm{pow}_H(L)$ given automata for $L$ and for the exponents. We combine the distinction between old and new powers in \cite{FazekasPowers} with Theorem~\ref{translation}. This also covers the case of finitely many primitive roots and infinite unary regular $H$ discussed in \cite[Section~5]{Lischke}, extending the finite-exponent setting of \cite{HLL}.

\begin{theorem}[Powers with prescribed exponents]\label{thm:powers}
Given a finite automaton for $L$ over any finite alphabet and a formula of $\MM$ defining $K=H\cap D$, one can decide whether $\mathrm{pow}_H(L)$ is regular. In particular, this is decidable for every unary regular exponent set given by an automaton.
\end{theorem}

A nonempty word is \emph{primitive} if it is not a proper power. Every nonempty word is a positive power of a unique primitive word, its \emph{primitive root}. The input $L$ can have infinitely many roots even when the answer is positive, as $H=\{1\}$ shows.

\begin{proof}
After determinising a unary automaton, follow the orbit of its initial state to obtain an ultimately periodic description of its accepted lengths. Thus it suffices to prove the first assertion. Ignore the empty word, which has no effect on regularity.

\emph{Which words contribute new powers?} Put
$A=\mathrm{pow}_H(L)\cap\Sigma^+$, and let $B=L\cap\Sigma^+$ if $1\in K$
and $B=\varnothing$ otherwise. We can test $1\in K$ by
Corollary~\ref{Mdecision}. Define
\[
 E=A\setminus B,\qquad
 W=\{u\in L\cap\Sigma^+:\exists k\in K\ (u^k\notin B)\}.
\]
Every word in $E$ is a proper power. Moreover, $E$ and $W$ have exactly
the same primitive roots, since $u$ and $u^k$ have the same primitive
root for $u\ne\varepsilon$ and $k>0$.

We can construct an automaton for $W$ before knowing whether $A$ is
regular. Take a complete deterministic automaton for $B$, with initial
state $q_0$ and final states $F$. For each state transformation $t$
induced by a word, the set $\{k\ge1:t^k(q_0)\notin F\}$ is effectively
ultimately periodic. Corollary~\ref{Mdecision} decides whether it meets
$K$. Track the transformation induced by the input and retain precisely
the nonempty words of $L$ passing this test.

\emph{How many roots must we check?} Recall the finite-root obstruction \cite[Theorem~20]{Lischke}.
In fact, if an $n$-state deterministic automaton accepts only finitely
many primitive words, every nonempty accepted word has primitive root of
length at most $n$. For a word of length greater than $n$, write it as
$xyz$ with a nonempty loop $y$ in its first $n$ letters. Fix $i$ sufficiently large that
$xy^iz$ is a proper power and $|y^i|\ge |xy^iz|/2+|y|$. For its primitive root $q$ we have
$|q|\le |xy^iz|/2$ and $|y^i|\ge |q|+|y|$. Inside $y^i$ two factors of
length $|q|$ starting $|y|$ positions apart coincide. They are rotations
of $q$, so $q$ is invariant under cyclic shift by $|y|$. Its letters are therefore constant on residue classes modulo $\gcd(|q|,|y|)$. Primitivity forces this gcd to be $|q|$, giving $|q|\mid |y|$. Deleting $i-1$ copies of $y$
therefore preserves the phase and leaves $xyz$ a power of $q$.

If $A$ is regular, so is $E=A\setminus B$. As $E$ has no primitive words, the bound gives finitely many roots for
$E$ and hence for $W$. We can test this necessary condition. For an
$n$-state deterministic automaton for $W$, list the primitive words $p$
of length at most $n$ with $W\cap p^+\ne\varnothing$. Call the list $P$.
Test $W\subseteq\bigcup_{p\in P}p^+$. If $W$ has finitely many roots it
contains finitely many primitive words, so the bound proves that the
test succeeds. Conversely, success gives the complete list of roots.

\emph{Testing the exponents.} On success let $J_p=\{j\ge1:p^j\in L\}$ for $p\in P$. These sets are
effectively ultimately periodic. By uniqueness of primitive roots,
\[
 \{n\ge1:p^n\in A\}=J_pK,\qquad
 A=B\cup\bigcup_{p\in P}\{p^n:n\in J_pK\}.
\]
The second equality holds because every word outside $B$ in $A$ has a root in $P$. The first equality uses all of $L$, including words whose allowed powers
already lie in $B$. If $A$ is regular, reading copies of $p$ in its
automaton shows that $J_pK$ is ultimately periodic. Conversely, if all
these sets are ultimately periodic, the second equality gives a regular
language. Each product is definable in $\MM$, so Theorem~\ref{translation}
decides all the remaining tests.
\end{proof}

The decision is independent of whether $0\in H$. If this extra bit is supplied, we can also construct an automaton on success. Use the descriptions returned by Theorem~\ref{translation} for the slices, take the union with $B$ and add $\varepsilon$ exactly when $(0\in H\land L\ne\varnothing)\lor(\varepsilon\in L\land K\ne\varnothing)$.

For example, let $L=b\{a,b\}^*\cup\{a\}$ and $H=\{1,2\}$. The words $ba^n$ are primitive for all $n\ge0$, yet squaring any word starting with $b$ leaves it in $L$. Thus $W=\{a\}$, $E=\{aa\}$ and a single root suffices.

For a negative instance, take $L=a(a^4)^+$ and $H=\{3,7,11,\ldots\}$. A product of some $d\ge5$ with $d\equiv1\bmod4$ and some $h\equiv3\bmod4$ is composite and $\equiv3\bmod4$. Conversely, a composite $n\equiv3\bmod4$ has such a divisor $d$, namely a prime factor $\equiv1\bmod4$ or a product of two possibly equal prime factors $\equiv3\bmod4$, and then $n/d\equiv3\bmod4$. So the lengths in $\mathrm{pow}_H(L)$ are the composite $n\equiv3\bmod4$. They do not form an ultimately periodic set: given a threshold and a period $P$, take a prime $q\equiv3\bmod4$ above the threshold. Then $q(1+4P)$ is a composite length congruent to $q$ modulo $P$ and modulo $4$, whereas $q$ is not a length. So $\mathrm{pow}_H(L)$ is not regular.

\subparagraph*{Congruence monoids.}
Baginski and Chapman asked whether the irreducible elements of an arithmetical congruence monoid $\{1\}\cup\{n:n\equiv a\bmod b\}$, where $1\le a\le b$ and $a^2\equiv a\bmod b$, form an eventually periodic set \cite{BaginskiChapman}, and Hartzer and O'Neill showed that they do exactly when $a>1$ and $a\mid b$ \cite[Theorem~1]{HartzerONeill}. More generally, for a modulus $b$ and a multiplicatively closed set $\Gamma$ of residues modulo $b$, the congruence monoid $H_\Gamma=\{1\}\cup\{n\in D:n\bmod b\in\Gamma\}$ is an ultimately periodic set. Its irreducible elements are defined in $\MM$ by $x\in H_\Gamma\land x\ne1\land\neg\exists y,z\,(y,z\in H_\Gamma\setminus\{1\}\land x=yz)$. Prime elements and the elements with a factorisation into exactly $k$ irreducibles are first-order as well, divisibility $x\mid w$ in $H_\Gamma$ being $\exists u\,(u\in H_\Gamma\land xu=w)$. Theorem~\ref{translation} therefore decides whether each of these sets is ultimately periodic, also when $\Gamma$ has several residues, and if so outputs a description. Properties that quantify over factorisations of unbounded length, such as half-factoriality, are not covered.

\section{Notation and dependencies}\label{app:notation}
{\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}p{.46\linewidth}>{\raggedright\arraybackslash}p{.2\linewidth}@{}}
\toprule
\textbf{Notation} & \textbf{Meaning} & \textbf{Introduced in}\\
\midrule
$\N$, $D$ & $\{0,1,\ldots\}$ and $\{1,2,\ldots\}$ & Section~\ref{sec:results}\\
$\UP$ & ultimately periodic subsets of $D$ & Section~\ref{sec:results}\\
$\CC$, $\CC_d$ & Boolean combinations of unary and ratio tests & Definition~\ref{class}\\
$\MM$, $\RR$ & $(D,\times,(U)_{U\in\UP})$ and $(D,\times,R)$ & Section~\ref{sec:results}\\
$R_{p,\bar e}$, splitting prime & section at $p$; prime with finitely many sections & Section~\ref{sec:results}\\
$[n]_m$, step & $1+mn$; an $m$ with arithmetic on $1+m\N$ definable & Section~\ref{sec:results}\\
$M$; $\Delta$ & computed step; least step, the product of the splitting primes & Theorem~\ref{failure}, Section~\ref{sec:counting}; Theorem~\ref{thm:optimal-step}\\
$\nu_p$, $\ppart xp$, $\supp$, $\omega$ & exponent of $p$, $p$-part, prime divisors, their number & Section~\ref{sec:prelim}\\
$U_N$, $\varphi(N)$ & units modulo $N$ and their number & Section~\ref{sec:prelim}\\
$\Inf_u$ & infinitude test & Lemma~\ref{inftest}\\
$Q$, $S$, colours & period and special primes of a formula; colouring of the primes & Definition~\ref{colourdef}\\
$P$, $\evr Rr$, $\ev R$, $E$ & fibre period, eventual answers, exceptions & Section~\ref{sec:membership}\\
cover, $\restr E{a,b,i}$ & covering hyperplanes and restriction to one of them & Definition~\ref{coverdef}, \eqref{reconstruct}\\
$\sim_w^Q$ & equality of profiles at $w$ with modulus $Q$ & Definition~\ref{profdef}\\
$\aux$, $\auxint$, \every, \intended & auxiliary integers, intended values and the markers & Section~\ref{sec:extraction}\\
$L$, $\QL$, $\TL$, $J_r$, $(A_j,B_j,d_j)$ & union of lines and its data & Theorem~\ref{extraction-thm}\\
$E_t$, $\Prov$, $\beta$ & fibre, provisional relation, fibre bound & Lemma~\ref{thin}\\
$\Hit$, $H$, $t_0$, $S_*$ & hits, witness test, base input, primes left out of selections & Section~\ref{sec:support}\\
$\QAr$, ambient, internal & copy of $(\N,+,\times)$ on the classes of equal $\omega$ & Section~\ref{sec:support}\\
$\equiv^L_v$, $\cnt v$, transversal & equivalence on primes; number of its infinite classes & Section~\ref{sec:counting}\\
$\DL$, $\Hits_v$, $\Stab_v$ & modulus, hit residues, their stabiliser & Section~\ref{sec:counting}\\
$\Pow$, $\Read$, $\mathcal P(x)$ & prime powers, reading test, prime-power divisors & Section~\ref{sec:reading}\\
$\Val_B$, $\Code$ & numerical value of integers coprime to $B$; coding of $1+M\N$ & Section~\ref{sec:reading}\\
$F_I$, $g_I$, $h$ & disagreement set, gap, scaling exponent & Section~\ref{sec:gaps}\\
$\mu$, $f$, $\lambda$, $\preccurlyeq$ & least witness bound, its sampling, exponent, internal bound & Section~\ref{sec:minima}\\
\bottomrule
\end{tabular}}

\subparagraph*{Dependencies.}
\begin{itemize}
\item Theorem~\ref{dich}: (i)$\Rightarrow$(ii) in Section~\ref{sec:decidable}; (ii)$\Rightarrow$(iii) by Corollary~\ref{Mdecision}; (i)$\Rightarrow$(iv) by Proposition~\ref{tree-prop}; (i)$\Rightarrow$(v) by Lemma~\ref{lem:colour}; failure of (i) refutes (iii) and (v) by Theorem~\ref{failure}, hence (ii) by Corollary~\ref{Mdecision} and (iv) by \cite{BG}; (ii)$\Rightarrow$(vi)$\Rightarrow$(i) in Section~\ref{sec:least-step}. Corollary~\ref{cor:symm}, from Theorem~\ref{symm} and Lemma~\ref{lem:colour}, gives (ii)$\Rightarrow$(i) directly. Theorem~\ref{thm:covertest} decides (i).
\item Theorem~\ref{failure}: Theorem~\ref{extraction-thm}, from Lemma~\ref{change}, Proposition~\ref{reduce}, Lemmas~\ref{changes} and~\ref{thin} and Proposition~\ref{afffamily}; then Lemma~\ref{realisation} and Proposition~\ref{omega}, giving Corollary~\ref{degreecor}; then Lemmas~\ref{orbit}, \ref{factor} and~\ref{goodratio}, Theorem~\ref{readthm} and Proposition~\ref{valprop}, giving Corollary~\ref{cor:coprime}. Lemma~\ref{lem:guess} removes the auxiliary integers.
\item Theorem~\ref{thm:optimal-step}: (ii)$\Rightarrow$(iii)$\Rightarrow$(i) by the splitting argument of Section~\ref{sec:least-step}; (i)$\Rightarrow$(ii) by Lemma~\ref{lem:gaps}, the test \eqref{eq:diff} and Proposition~\ref{valprop}, starting from Theorem~\ref{failure}.
\item Theorem~\ref{translation}: Corollary~\ref{cor:symm} and Theorem~\ref{profthm}. Sufficiency uses Lemma~\ref{proflemma}, decidability uses Corollary~\ref{Mdecision}, and necessity uses Lemmas~\ref{lem:colour} and~\ref{necessity} (Appendix~\ref{app:necessity}).
\item Corollary~\ref{largest} follows from Theorems~\ref{dich} and~\ref{failure}, Corollary~\ref{cor:transfer} from Theorem~\ref{failure}, Corollary~\ref{cor:korec} from Corollary~\ref{purecommon} and thus from Lemma~\ref{necessity} with $Q=1$, Corollary~\ref{cor:cachat} and Theorem~\ref{thm:powers} from Theorem~\ref{translation} and Corollary~\ref{Mdecision}, and Corollary~\ref{parallelthm} from Lemma~\ref{lem:finfib} and Theorem~\ref{thm:optimal-step}.
\end{itemize}
\section{Comparison with the Lean proofs}\label{app:lean}

The companion project \texttt{ArithmeticLean} for revision~16 uses Lean~4 and Mathlib at \texttt{v4.37.1}. The core takes Dirichlet's theorem on primes in arithmetic progressions as a hypothesis. The directory \texttt{Complete} discharges it using Mathlib and uses Mathlib's notions of computability, many-one equivalence and regularity. From the \texttt{anc/} directory of the source archive, run \texttt{python3 verify.py}. It builds both projects and prints the types and axiom dependencies recorded in \texttt{Complete/CHECKED.log}. The following names are relative to \texttt{Arithmetic}. Those in the last row belong to its namespace \texttt{PowersLang}.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Result} & \textbf{Lean declarations} & \textbf{Conclusion}\\
\midrule
Theorem~\ref{dich} & \texttt{theorem2}, \texttt{all\_answers} & Six equivalent conditions\\
Theorem~\ref{failure} & \texttt{theorem3}, \texttt{theorem3\_manyOne} & Arithmetic and reductions\\
Theorem~\ref{thm:optimal-step} & \texttt{theorem4}, \texttt{leastProgression} & Splitting primes and steps\\
Theorem~\ref{translation} & \texttt{theorem5}, \texttt{recognize} & Recognition and translation\\
Theorem~\ref{thm:powers} & \texttt{prescribedPowers}, \texttt{cachat} & Regularity of powers\\
\bottomrule
\end{tabular}
\end{center}
Theorems~\ref{dich}--\ref{thm:optimal-step} take a single Presburger predicate on $D$ of arbitrary arity, given by an additive formula. Outside $\CC$ the programs return formulas over multiplication and $R$ with proofs of parameter exclusion and correctness on every tuple. Theorem~\ref{translation} takes a formula of $\MM$. The other applications are covered in part, including the finite-fibre obstruction and calculations for the edge and progression examples.

\subparagraph*{Two ways to decide membership.}
Algorithm~\ref{alg:cover} computes a semilinear decomposition at each recursive call. The verified program \texttt{analyzeAll} first tries the graphs $y=ax+b$ with $a,b\in\{1,2,3\}$ in arity two, or a successor section obtained by taking the trailing entries to be $1$ in higher arity. If this fails it interleaves two searches. It uses the existence of a rejecting branch, without having to compute a particular decomposition.
\begin{itemize}
\item Enumerate $\CC$-descriptions and check equivalence with the input by Presburger elimination.
\item Enumerate binary relations obtained by the operations of Section~\ref{sec:extraction}, including choices for the auxiliary integers. Try both constructions of $\Prov$ and enumerate the bounds $k,\beta$ as needed. Always impose the size test of Lemma~\ref{thin}. For the designated choice of auxiliary integers, try finite data for \eqref{linesformula}. Check the equivalence on the whole tail, check separately that each active line gives a positive integer at every relevant input, and require an active line with $A_i>0$ and $B_i\ne0$. These are finite checks and Presburger tests.
\end{itemize}
A successful second search gives all that Sections~\ref{sec:support}--\ref{sec:reading} need. For any fixed guesses, the operations preserve Presburger definability and the size test guarantees Proposition~\ref{afffamily} applies. For the intended guesses we have the checked lines. Thus the resulting progression excludes membership in $\CC$ by the splitting argument. Conversely, Theorem~\ref{extraction-thm} supplies successful data whenever $R\notin\CC$. The searches therefore decide the same property as Algorithm~\ref{alg:cover}.

\subparagraph*{The first and least steps.}
The proofs share the change equations and last full block of Section~\ref{sec:extraction}, the incidence tests on prime supports, and the successive class counts. The program may enlarge $S_*$ in Lemma~\ref{realisation} to an initial segment of the primes and keep repeated factors in $M$. For the many-one equivalence in Theorem~\ref{failure}, the forward translation interprets arithmetic on the progression, and the backward translation restricts quantifiers to positive values and replaces $R$ by its additive formula. Lean defines both on sentence codes by course-of-values recursion, proves them primitive recursive and proves truth preservation for every natural number, sending a number that codes no sentence to one that codes no true sentence. Primitive recursion here is the development's own inductive definition, which \texttt{Complete} maps to Mathlib's \texttt{Primrec}. For Theorem~\ref{thm:optimal-step} the program checks all primes up to $M$ by a bounded word search for a long gap, although only divisors of $M$ are needed. It finds the exponent in \eqref{eq:diff} by the test under \emph{Finding the exponent by a search} in Appendix~\ref{app:sharp}. Different successful choices can change $M$ and the formulas. The set of splitting primes, hence $\Delta$, is independent of them.

\subparagraph*{Starting with a shift.}
The program in \texttt{FromShift} can even start with a parameter-free definition of the graph of $S(t)=t+M$ on $1+M\N$. Projection gives its domain. For $x,y,z$ in this domain, which is closed under multiplication and $S$, test
\[
 S(zx)S(zy)=S^{M}\bigl(zS(zS(xy))\bigr),
\]
where $S^M$ denotes $M$ successive applications. Subtracting the right side from the left gives $Mz(x+y-z-1)$. Thus the test says $x+y=z+1$, exactly coded addition. Now $[i]_M[j]_M=[i+j+Mij]_M$, so to test a proposed product $[k]_M$ compare the ambient product with the coded sum of the two inputs and $M$ copies of $[k]_M$. If we start with a shift defined using parameters, the same calculation retains them. The splitting argument of Theorem~\ref{thm:optimal-step} is what lets us dispense with them.

\subparagraph*{How the dichotomy is proved.}
For Theorem~\ref{dich}(ii)$\Rightarrow$(i) the formal proof uses splitting as in Section~\ref{sec:least-step}, rather than decidability or the prime symmetry argument of Section~\ref{sec:symmetry}. For (iv)$\Rightarrow$(i) the main text uses decidability. Here is the direct proof used in Lean, which also works if one integer has infinitely many codes.

\subparagraph*{Short representatives in finite fibres.}
Let a synchronous automaton test a binary relation on codes and another test equality of the elements they represent. Require the first to reject invalid codes. There is a constant $C$ depending only on the machines such that, for every input tree $t$ whose fibre contains finitely many \emph{elements}, each of them has an output code of height at most $\operatorname{ht}(t)+C$. The empty tree has height zero.

To see this, allow both sets of accepting states to vary, keeping the transitions fixed. At the empty input there are only finitely many such pairs of sets. Whenever the second test is an equivalence relation on the accepted outputs with finitely many classes, choose one tree per class. A common height bound $C$ exists for all these choices.

Induct on the height of the input with the same assertion for every pair of accepting sets. An empty output already suffices for its class. Otherwise fix its root and right subtree, varying only its left subtree. The root transition turns the first test into a test on the left children with a new accepting set. For equality insert both candidate subtrees into the same fixed context. This too changes only the accepting set. The resulting classes inject into the original classes by insertion. Induction thus replaces the left subtree by a short one in its class. Fix this replacement and repeat on the right. Each replacement has height at most the corresponding input child height plus $C$. Adding the root gives the required bound.

\subparagraph*{A finite fibre growing too fast.}
Suppose $R\notin\CC$. Work with the indices in the progression of Theorem~\ref{failure}. For $x\ge1$ let $F(x,y)$ mean that $y\le z$ for every $z>0$ for which some $m\ge x$ satisfies
\[
             \forall i\quad (1\le i\le x\ \longrightarrow\ i\mid m\ \land\ (1+im)\mid z).
\]
All variables here are indices, so this is first-order on the progression. Taking $m=x!$ and $z=(1+xm)!$ shows that the fibre is finite. Conversely, the factors $1+im$ are pairwise coprime. For $i<j$ a common divisor is coprime to $m$ and divides $(j-i)m$, hence divides $j-i$, which divides $m$. Thus the product divides $z$ and is at least $x^x$. The fibre contains $0,\ldots,x^x$.

If a tree presentation existed, Appendix~\ref{app:tree} would give an automaton for $F$ on codes for $[x]_M,[y]_M$. Let $a$ be the alphabet size and $L(h)$ the number of trees of height at most $h$. Then
\[
                  L(0)=1,\qquad L(h+1)=1+aL(h)^2.
\]
If $x\ge\max\{L(h),a+1,3^{C+1}\}$, each step at most cubes the current upper bound, giving $L(h+C+1)\le x^{3^{C+1}}\le x^x$. Choose $x_0$ satisfying this condition at $h=0$ and let $H$ bound the heights of chosen codes for all indices through $x_0$. Set $x_{i+1}=x_i^{x_i}$. Inductively $x_i\ge L(i(C+1))$, while all indices through $x_i$ have codes of height at most $H+iC$, by the fibre bound applied to a code for $x_{i-1}$ at each step. At $i=H$ this requires at least $L(H(C+1))+1$ distinct trees of height at most $H(C+1)$, a contradiction.

\subparagraph*{Truth on sentence codes.}
The formal statement of (iii) uses Mathlib's \texttt{ComputablePred} on the set of numbers coding true parameter-free sentences. The coding combines syntax tags and subexpressions by the pairing function $(a+b)^2+a+1$. Each component is smaller than the pair and can be recovered by bounded search. Numeral literals in the source arithmetic are a definitional extension. Malformed inputs are rejected. For this coding \texttt{complexity\_boundary} gives a little more.

If $R\in\CC$, the truth test is primitive recursive for the fixed presentation. The formula table uses the key $\langle i,n\rangle=(i+n)^2+i+1$ for formula code $i$ and context size $n$. Passing under a binder increases $n$ by one, but the drop in the formula code still decreases the key. We tabulate results by increasing key, checking arities and variable indices. The Boolean operations use finite tables. Projection uses subsets of the old state set, with the computation below the visible input stabilising after at most as many strict enlargements as there are states. Thus each table is obtained by bounded loops from the preceding tables. For sentence code $i$ it suffices to iterate through key $\langle i,0\rangle=i^2+i+1$, a primitive recursive bound.

If $R\notin\CC$, even an arithmetic formula $T$ recognising truth on genuine sentence codes is impossible. For the code $i$ of a unary formula $\psi$, let $d(i)$ code the sentence asserting $\psi([i]_M)$. To name $[i]_M$ start at the multiplicative identity and use a chain of $i$ copies of the fixed shift formula. The graph of this operation on codes is arithmetical. Indeed the intermediate codes are obtained by iterating fixed syntax constructors. Any finite list $b_0,\ldots,b_i$ can be represented by the remainders of one number modulo $1+(j+1)m$, $0\le j\le i$, by choosing $m$ larger than the entries and divisible by $(i+1)!$. The moduli are pairwise coprime as above, so the Chinese remainder theorem applies. Arithmetic can check the initial code, every consecutive pair and the final construction. The same operations on numbers define $d$ even on invalid codes, whose values do not matter.

Translate the arithmetic formula $\neg T(d(n))$ to a unary formula $\psi$ on the progression and take $i$ to be the code of \emph{that translated formula}. The sentence with code $d(i)$ holds exactly when $\neg T(d(i))$, a contradiction. Neither truth nor its complement is recursively enumerable, since a finite accepting computation can be coded in arithmetic in the same way.

\subparagraph*{Recognising additive relations.}
Let $B$ be the largest parameter, threshold or period of the input formula of $\MM$, or $0$ if there is none. Lean takes $Q=B!$ and all primes up to $B$ as special, which refines the colouring of Definition~\ref{colourdef}. The program \texttt{recognize} first tries checked shortcuts on the syntax and otherwise decides \eqref{prof-test} with unrestricted $w$. After a positive answer it enumerates $\CC$-descriptions, checks their equivalence with the input in $\MM$ and returns the first one found with an additive formula, whereas Section~\ref{sec:reverse} keeps the profile classes meeting $R$. The Lean proof of necessity uses the groups and multipliers of Appendix~\ref{app:necessity}. Lemma~\ref{necessity} for arbitrary $Q$ and $S$, which Appendix~\ref{app:pure} uses, is proved only in the paper.

\subparagraph*{Powers of regular languages.}
The procedure \texttt{answer} in \texttt{Complete/PowerDecision.lean} decides the problem in Theorem~\ref{thm:powers}. We work in \texttt{Arithmetic.PowersLang}. The theorem \texttt{prescribedPowers} proves its equivalence with Mathlib's \texttt{Language.IsRegular} for the full power language, for any choice of membership at exponent zero. The procedure \texttt{cachatTest} takes two automata and \texttt{cachat} proves its correctness. Words are lists. A machine has a finite state type with decidable equality and a Boolean final-state test. An order on the finite input alphabet is used to enumerate candidate words.

The modules \texttt{PowerWords} and \texttt{PowerBound} establish the primitive-root bound by indexing periodic words. The algorithm uses the number of reachable states of the witness automaton. It filters candidate words by testing whether their powers meet $W$, and checks primitivity when building the cover and testing slices. The unary case in \texttt{PowerOrbit} converts automata to ultimately periodic predicates. The product test in \texttt{PowerUnary} invokes the general class criterion of Theorem~\ref{translation}. For unary automaton input the earlier intersection tests can be performed directly by finite automata. The verified output is the regularity decision. The optional construction of a final automaton described in Appendix~\ref{app:further} is not part of this output.

\subparagraph*{Locating the proofs.}
The following files in the \texttt{Arithmetic} directory give starting points for comparing the individual arguments. The wrappers in \texttt{Complete} discharge the hypothesis on primes in arithmetic progressions.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Argument & Lean files (extension \texttt{.lean})\\
\midrule
Prime exponents and tree automata & \texttt{Slots}, \texttt{TreeCompare}, \texttt{TreePred}, \texttt{TreeProj}\\
Membership and the two searches & \texttt{Dichotomy}, \texttt{EasySearch}, \texttt{FirstSearch}\\
Section~\ref{sec:reverse} and Appendix~\ref{app:necessity} & \texttt{MProfile}, \texttt{MDecision}, \texttt{MoveM}, \texttt{Theorem5}\\
Section~\ref{sec:extraction}, reduction and row bounds & \texttt{UniformLines}, \texttt{Binary}, \texttt{Changes}, \texttt{Cap}\\
Sections~\ref{sec:support}--\ref{sec:reading}, formulas and maps & \texttt{IncidenceFO}, \texttt{TransversalFO}, \texttt{Reductions}\\
Section~\ref{sec:least-step}, gaps and least step & \texttt{Gap}, \texttt{Seed}, \texttt{Assembly}\\
Finite fibres and tree height & \texttt{TreeBounds}, \texttt{TreeCount}, \texttt{TreeGrowth}\\
Truth on sentence codes & \texttt{NumCompiler}, \texttt{PRCompiler}, \texttt{Tarski}\\
Reductions on sentence codes & \texttt{ArithCode}, \texttt{ForwardCode}, \texttt{BackwardCode}, \texttt{ManyOne}\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\subparagraph*{Checking the statements.}
The directory \texttt{PaperAudit} contains a second formulation of the five results in the table at the start of this appendix. For each group below, a specification was written from the manuscript before consulting the corresponding Lean declarations. The files prove the connections between the two formulations. They reuse the original mathematical proofs. The following examples indicate which choices of representation matter.

\begin{itemize}
\item \emph{Theorems~\ref{dich} and~\ref{translation}.}
The file \texttt{TwoFive} starts with a language for $(D,+)$ without constants. It eliminates positive literals by defining $1$ as the unique element that is not a sum of two elements. It treats $\CC$ as the Boolean closure of the tests in Definition~\ref{class}, including both truth values in arity zero. For tree presentations it requires the automata for the atomic relations to reject tuples containing an invalid code. Intersecting with the domain tests gives this property. The file \texttt{Interfaces} also shows that if the two input formulas, one additive and one in $\MM$, define the same relation, both recognition procedures answer yes.

\item \emph{Theorems~\ref{failure} and~\ref{thm:optimal-step}.}
The file \texttt{ThreeFour} checks the exclusion of names throughout a formula, the graphs of the operations under $i\mapsto 1+mi$ and the least positive step. It distinguishes ordinary addition from coded addition, which at $m=1$ sends $(x,y)$ to $x+y-1$. The product of the list of splitting primes is taken without repetitions, with empty product $1$.

Preservation of truth sets alone would allow a reduction to map a false sentence to an invalid code. The file \texttt{SentenceCodes} proves that both primitive recursive maps send every sentence to a sentence, agree with the syntactic translations and send invalid codes to $0$, which encodes no sentence. The coding of true arithmetic admits numerals as a definitional extension.

\item \emph{Theorem~\ref{thm:powers}.}
The file \texttt{Powers} uses Mathlib automata and forms $u^k$ by concatenating $k$ copies of the same word. It checks both input conventions. In particular, adding $0$ to $H$ can change membership only for $\varepsilon$, and then only if $L$ is nonempty. The decision is correct for either choice at $0$.
\end{itemize}

\subparagraph*{Checking the proof terms.}
The script \texttt{verify.py} also checks the comparison proofs and reports their axioms. The five comparison modules contributed 675 safe declarations. The axiom audits of these modules and of the two projects found exactly \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

We exported the ten declarations in the table and forty comparison declarations, together with their dependencies, using \texttt{leanexport}. Con-Leche in verified mode accepted all $73\,290$ records. Nanoda and Lean4Lean also accepted the full export. Nanoda counted $76\,111$ names, including constructors and recursors. From \texttt{anc/}, repeat the checks with \mbox{\texttt{python3 PaperAudit/kernels.py ../results}} using a fresh directory.

We compared the elaborated types of the fifty targets with those in revision~15 (Lean and Mathlib \texttt{v4.19.0}). After ignoring bound names and export bookkeeping, 45 matched directly. The other five matched after accounting for Mathlib's new representation of sets. For example, the file \texttt{PowerMathlib} proves that viewing a word predicate as a language preserves membership.

These checks concern the formal statements and proofs in this revision. The interpretation of the definitions and the arguments given only in the paper still require mathematical review.

\end{document}